\documentclass[11pt,a4paper,twoside]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage[paper=a4paper,left=26mm,right=26mm,top=26.5mm,bottom=28.6mm,headheight=22.3pt,headsep=17pt,footskip=20pt]{geometry}
\usepackage{booktabs,array,tabularx,lmodern,amsmath,amssymb,amsthm,mathtools,xcolor,fancyhdr,microtype,enumitem,graphicx,hyperref,bookmark}
\newcommand{\titlefont}{\fontencoding{OT1}\fontfamily{cmss}\mdseries\fontsize{20.74}{25}\selectfont}
\newcommand{\headingfont}{\normalfont\fontencoding{OT1}\fontfamily{cmr}\fontseries{bx}\selectfont\color{navy}}
\DeclareFontFamily{T1}{paperlmtt}{\hyphenchar\font=-1 }
\DeclareFontShape{T1}{paperlmtt}{m}{n}{<-10>s*[.90]ec-lmtt8<10-11>s*[.90]ec-lmtt9<11->s*[.90]ec-lmtt10}{}
\DeclareFontShape{T1}{paperlmtt}{m}{it}{<->s*[.90]ec-lmtti10}{}
\DeclareFontShape{T1}{paperlmtt}{m}{sl}{<->s*[.90]ec-lmtto10}{}
\DeclareFontShape{T1}{paperlmtt}{bx}{n}{<->s*[.90]ec-lmtk10}{}

\microtypesetup{expansion=false}
\definecolor{navy}{HTML}{183653}
\definecolor{ink}{HTML}{172432}
\definecolor{teal}{HTML}{006B61}
\definecolor{rulegray}{HTML}{B5C9CD}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
 pdftitle={Hilbert’s twenty-second problem on uniformization. A proposed solution in arbitrary dimension},pdfauthor={Adam Henriksson},
 pdfsubject={Uniformization of analytic relations, exact images and covering spaces},pdfdisplaydoctitle=true}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .35pt\hfill}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrule}{}\fancyfoot[C]{\sffamily\small\color{teal}\thepage}}
\setlist[enumerate]{leftmargin=2em,itemsep=2.3pt,topsep=4pt,parsep=0pt}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.7ex \@plus -.8ex \@minus -.3ex}{1.2ex \@plus .2ex}{\headingfont\fontsize{17.28}{21}\selectfont\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.5ex \@plus -.7ex \@minus -.3ex}{1.1ex \@plus .2ex}{\headingfont\fontsize{14.4}{18}\selectfont\raggedright}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}{-2.3ex \@plus -.5ex \@minus -.2ex}{.95ex \@plus .2ex}{\headingfont\large\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname\quad}
\makeatother
\newtheoremstyle{paper}{8pt plus 2pt minus 1pt}{7pt plus 1pt}{\normalfont}{}{\color{navy}\bfseries}{.}{.45em}{\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}
\theoremstyle{paper}
\newtheorem{mainresult}{Main Theorem}[section]
\newtheorem{thm}{Theorem}
\newtheorem{variant}{Proposition}

\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\lead}[1]{\par\addvspace{7pt}\noindent{\color{navy}\bfseries #1.}\enspace\ignorespaces}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\PP}{\mathbb P}

\newcommand{\G}{\Gamma}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}

\newcommand{\Z}{\mathbb Z}\newcommand{\Deck}{\operatorname{Deck}}
\newcommand{\TT}{\mathcal T}
\newcommand{\sm}{\smallsetminus}
\newcommand{\oo}{\mathcal O}\newcommand{\inter}{\operatorname{int}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\paper}[2]{\href{#1}{\emph{#2}}}
\newcommand{\zen}[2]{\doi{10.5281/zenodo.#1}{#2}}
\newcommand{\lean}[1]{\leavevmode{\ttfamily\color{teal}\detokenize{#1}}}

\definecolor{fade}{HTML}{4D6276}
\definecolor{pale}{HTML}{EBF6F3}
\begin{document}
\color{ink}\thispagestyle{first}
\pdfbookmark[1]{A proposed solution in arbitrary dimension}{front}

\begingroup\centering
{\titlefont\color{navy}%
\vphantom{Hj}\smash{\scalebox{.935}[1.10]{\fontseries{bx}\selectfont Hilbert’s twenty-second problem on uniformization}}\\A proposed solution in arbitrary dimension\par}
\vspace{10pt}
{\Large\color{navy}Adam Henriksson\par}
\vspace{3pt}
{\normalsize\color{teal}Revised January 4, 2027\par}
\vspace{10pt}
{\bfseries\color{navy}Abstract\par}
\endgroup
\begingroup\small
\smallskip
\noindent
Let $Y$ be the connected continuation of a regular analytic germ of dimension $d>0$. We construct a tuple of single-valued holomorphic functions on the unit polydisc. The tuple attains every regular place of $Y$. Its full symmetry group is infinite cyclic. For any integer $m\ge1$ we can arrange that the number of orbits over each place lies between $m$ and a bound depending only on $m,d$. Any equation that vanishes on the initial germ and is holomorphic near the entire position image holds identically after substitution.

For irreducible analytic sets we attain all singular points as well. We determine which omissions are possible while retaining the smooth locus. For $d\ge1$ a second map attains every place of $Y$. Its restriction to a connected invariant open set is a regular covering of a connected open subset of $Y$ of full measure. Such a covering need not exist over the whole target. A smooth affine cubic admits no unramified covering by a domain in $\mathbb C^d$. Some complex manifolds are not quotients of such domains even with branching.

We describe all regular covering triples of a Riemann surface up to isomorphism and in coordinates on the Riemann sphere. We classify planar coverings with prescribed ramification and describe coverings over dense images in any dimension. For analytic sets in affine domains we classify the pairs $(U,G)$ admitting invariant coordinates that attain every smooth point.

\medskip
\noindent We present a computer-assisted proof, verified in Lean. The results require further verification. Lean checks the main parametrizations and the classification by paths. Main Theorem~\ref{main-result} (Section~\ref{AT-start}) and the higher-dimensional classification have written proofs only (Section~\ref{formal}).

\par\endgroup
\vspace{7pt}
{\color{rulegray}\hrule height .45pt}
\section{The uniformization problem}\label{questions}
Consider the curve
\[
             y^2=x^2(1+x),\qquad (x,y)=(t^2-1,t(t^2-1)).
\]
A \emph{regular place} records a point together with a smooth branch through it. The origin has two such places, with slopes $1$ at $t=1$ and $-1$ at $t=-1$. Omitting $t=-1$ loses the second place but no point of the curve. Indeed, $t=1$ still gives the origin and elsewhere $t=y/x$.

Hilbert asks for single-valued automorphic functions satisfying the relation identically \cite[pp.~290--291]{A-hilbert}. In Newson’s translation \cite{A-newson} each regular place must be “actually reached and represented”. A boundary limit does not suffice. Hilbert then asks about three or more variables, referring to Picard’s work (see e.g.\ \cite{A-picard}). See also Laugel’s translation \cite{A-laugel}.

\begin{mainresult}[Proof in Section~\ref{unified}]\label{main-result}
Let $Y$ be the connected continuation of a regular place of dimension $d\ge1$ in $\C^n$, with position map $\pi$. For the fixed cyclic action in \eqref{puncture} there is a surjective local biholomorphism $g:\D^d\to Y$ such that
\[
  \Aut(\pi\circ g)=\Aut(g)=\G\simeq\Z,\qquad
  1\le\#\bigl(g^{-1}(y)/\G\bigr)\le
  \begin{cases}71 & d=1,\\ 2d+1 & d\ge2\end{cases}
  \quad(y\in Y).
\]
On a connected $\G$-invariant open set $D_0\subseteq\D^d$, the same map is a regular covering of a connected open set $V\subseteq Y$ of full measure, with full deck group $\G|_{D_0}$.

If a system of holomorphic equations on a domain in $\C^n$ has a reduced irreducible zero set $X$ of dimension $d$, there is a holomorphic surjection $H:\D^d\to X$ with $\Aut(H)=\G$. Local biholomorphy, the orbit bounds and the covering assertion hold over $X_{\reg}$.
\end{mainresult}
\clearpage

\noindent{\headingfont\Large Parametrizations and coverings}\par
\smallskip
\begin{center}
\begingroup\small\renewcommand{\arraystretch}{1.015}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.297\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.207\linewidth}@{}}
\toprule
\textbf{\color{navy}Formulation}&\textbf{\color{navy}Requirement}&\textbf{\color{navy}Result}\\
\midrule
Hilbert, XXII \cite{A-hilbert,A-newson}&Attain all regular places and satisfy the continued relation&Theorem~\ref{places} and Prop.~\ref{marked}\\
\addlinespace[2pt]
\emph{Hilbert problems}, 22 \cite{A-hilprobs}&Single-valued parameters on a manifold of dimension $d$&Theorem~\ref{manifold}, p.~\pageref{manifold}\\
\addlinespace[2pt]
Analytic equations \cite{A-ency}&Continued equations, solution branches and their projections&Props.~\ref{marked}, \ref{allbranches}, \S\S\ref{newforms}--\ref{positions}\\
\addlinespace[2pt]
Normalized curves \cite{marden,A-ency}&Universal covering, pullbacks and extension at the punctures&pp.~\pageref{curves}, \pageref{ends}--\pageref{models}\\
\addlinespace[2pt]
Polynomial systems \cite{A-yang}&One tuple per irreducible set, including singular values&Theorem~\ref{systems}, \S\ref{unified}\\
\addlinespace[2pt]
Exceptional points&Which omissions are forced by the equations or the action?&\S\S\ref{prescribed}, \ref{fill}, \ref{alltargets}\\
\addlinespace[2pt]
\emph{Uniformization}, general definition \cite{A-ency}&A regular covering over a dense image with the full deck group&Thms.~\ref{dense}, \ref{denseclass} and Prop.~\ref{AT-badposition}, pp.~\pageref{dense}--\pageref{denseclass}\\
\addlinespace[2pt]
\emph{Uniformization}, Riemann surfaces \cite{A-ency}&All covering triples for a given surface, their groups and coordinates&Theorems~\ref{A-t:triples}, \ref{paths} and~\ref{A-t:coordinates}, pp.~\pageref{A-t:triples}--\pageref{A-t:coordinates}\\
\addlinespace[2pt]
Attainment and covering&Attain every place and cover a dense set of places or positions&Main Thm.~\ref{main-result}, Thm.~\ref{AT-main}, \S\S\ref{both}--\ref{unified}\\
\addlinespace[2pt]
Prescribed domain and group \cite{A-pairs}&Admissible pairs, limits along paths and prescribed orbit counts&\S\ref{pairs}, pp.~\pageref{pairs}--\pageref{counts}\\
\addlinespace[2pt]
Ramified surfaces \cite{A-ency}&Which local degrees are possible and which planar coverings realize them?&Prop.~\ref{ramified} and p.~\pageref{ram-exists}\\
\addlinespace[2pt]
Whole-space quotient&One orbit per fibre, prescribed orders and domains&\S\ref{whole}, pp.~\pageref{whole}--\pageref{divisor}\\
\bottomrule
\end{tabularx}\endgroup
\end{center}

\lead{Single-valued functions}
The entry \emph{Hilbert problems} describes “representing an algebraic or analytic manifold parametrically by single-valued functions” and records the higher-dimensional problem as largely open in 1998 \cite{A-hilprobs}. Fornæss and Stout \cite{A-spread} give a surjective local biholomorphism of finite valence. We arrange that puncturing one factor loses no value and pass to its cyclic cover. Here automorphy means invariance \cite{A-ency}. Meromorphic extension to a compactification is a separate condition (Section~\ref{ends}).

\lead{Several variables}
Hilbert leaves the domain and the number of orbits unspecified in higher dimensions. Shabat \cite[p.~224]{A-shabat} distinguishes this case from curves. Yang \cite[pp.~7--8]{A-yang} asks for a global representation of systems by single-valued automorphic functions. Theorem~\ref{systems} gives one tuple per irreducible component.

\lead{Coverings}
For a Riemann surface, \emph{Uniformization} says, “The general problem consists in finding and describing all such triples for a given Riemann surface” \cite{A-ency}. Poincaré \cite[\S9]{A-poincare} obtains the substitutions by comparing lifts of one place. Koebe \cite[pp.~199--202]{A-koebe10} treats the normal subgroup condition, and Weyl \cite[\S\S19--20]{A-weyl} distinguishes the covering surface from its conformal representation.

The general definition allows a dense image. For positions even this can fail (Proposition~\ref{AT-badposition}). The explicit request for all triples concerns Riemann surfaces. Theorem~\ref{denseclass} treats arbitrary dimension.

\lead{Global quotients}
The quotient $\D^d/\G$ is always $\D^*\times\D^{d-1}$. The region $D_0$ depends on $Y$, and $g$ identifies $D_0/\G$ with $V$. Thus each fibre in $D_0$ is one orbit, while the full fibre may contain several. The smooth cubic in Section~\ref{whole} is a quotient of a domain in $\C^d$ only with branching. For some manifolds even branching does not suffice (Proposition~\ref{k3}).

\clearpage
\section{Automorphic maps attaining every regular place}\label{attain}
Let a \emph{place} be a point of \(\C^n\) together with the germ there of a complex submanifold of dimension \(d\). A representative of the germ gives a place at each of its points. We can pass from one representative to the next where their germs agree. Write \(Y\) for the places obtained in this way from a fixed place \(a\), using connected representatives, and let \(\pi:Y\to\C^n\) give their positions. The manifold structure on \(Y\) is given below.

Write \(\D=\{z\in\C:|z|<1\}\). For a map \(p\) on \(\D^d\) put
\[
 \Aut(p)=\{\gamma\in\Aut(\D^d):p\circ\gamma=p\}.
\]
A tuple is automorphic under $\G$ if $\G$ is a discrete subgroup of $\Aut(p)$. The cyclic action below is free and properly discontinuous. A manifold is Hausdorff and second countable. Write $z'=(z_2,\ldots,z_d)$, omitting it for $d=1$, and set
\begin{equation}\label{puncture}
\begin{aligned}
 w(z)&=i(1+z)/(1-z),&
 P(z,z')&=(e^{2\pi i w(z)},z'),\\
 \tau(z,z')&=(w^{-1}(w(z)+1),z'),&
 \G&=\langle\tau\rangle .
\end{aligned}
\end{equation}
Thus $P$ is the universal covering of $\D^*\times\D^{d-1}$, where $\D^*=\D\sm\{0\}$. In the upper half-plane coordinate the first factor of the action is translation by integers.

\begin{thm}\label{places}
For every regular place \(a\) of dimension \(d\geq1\) there is a surjective local biholomorphism \(g:\D^d\to Y\). Put \(p=\pi\circ g=(p_1,\ldots,p_n)\). The map \(g\) can be chosen so that
\begin{enumerate}[label=\textup{(\roman*)}]
\item the image germ of \(p\) at each parameter \(t\) is the place \(g(t)\),
\item \(\Aut(p)=\Aut(g)=\G\), where \(\G\) is a fixed infinite cyclic group acting freely and properly discontinuously on the first factor of \(\D^d\),
\item for some \(B_d<\infty\), independent of \(a\) and \(n\),
\[
             1\leq \#\bigl(g^{-1}(b)/\G\bigr)\leq B_d\qquad (b\in Y),
\]
and the number of orbits is at least two for some \(b\in Y\).
\end{enumerate}
\end{thm}
The functions $p_i$ are single-valued. If $F$ is holomorphic near $\pi(Y)$ and vanishes on the initial germ, $F(p)=0$ throughout the polydisc by the identity theorem. For a local equation the identity persists along a chain on which the equation itself is continued. The example in Section~\ref{newforms} shows why this qualification matters. Part (iii) counts orbits over a \emph{place}. The fibre over a position is the union of such fibres over all places there. See \cite[\S1.1]{A-early} and \cite{A-orbit}.

\lead{The manifold of places}\label{A-s:places}
Two submanifolds through \(x\) represent the same place at \(x\) if they agree as sets in some neighbourhood of \(x\). For a submanifold \(V\) and a relatively open subset \(W\) of \(V\), put
\[
       [V,W]=\{(x,[V]_x):x\in W\}.
\]
Use these sets as a basis on the space of places of dimension \(d\). Indeed, if a place belongs to two such sets, the two representatives agree in a neighbourhood of its position. Projection to \(W\) gives the charts, with the usual local coordinates on \(V\). The changes of coordinates are holomorphic.

\begin{lem}\label{A-l:space}
The component \(Y\) of \(a\) is a connected, Hausdorff, second-countable complex \(d\)-manifold. The map \(\pi\) is locally a holomorphic embedding.
\end{lem}
\begin{proof}
The charts show that the space is locally path connected. The places reached by finite chains of intersecting connected charts form an open and closed set in the component, and hence give all of \(Y\).

Two places at different positions have disjoint neighbourhoods. Suppose that two places at \(x\) cannot be separated. Choose a common neighbourhood of \(x\) in which each representative is given by holomorphic equations. Take connected open pieces of the representatives about \(x\) in this neighbourhood. Their sets of places intersect, so the two pieces agree on a nonempty relatively open set. The equations for each piece vanish on the other by the identity theorem. Near \(x\) this gives equality of the two germs.

For second countability fix a countable basis of balls in \(\C^n\). For each such ball \(B\) take the relatively compact components of \(\pi^{-1}(B)\) in \(Y\). These open sets form a basis. To see this, take a compact chart neighbourhood \(K\) of a place \(b\), contained in the given neighbourhood, on which \(\pi\) is injective. Choose \(B\) about \(\pi(b)\) disjoint from \(\pi(\partial K)\). The component through \(b\) lies in the interior of \(K\).

Only countably many basis members meet a fixed compact set $L$. For each $B$, exhausting $B$ by compact sets writes $L\cap\pi^{-1}(B)$ as a countable union of compact sets. Each meets only finitely many components of $\pi^{-1}(B)$, since they form a disjoint open cover. Start with one basis member and adjoin all those meeting its compact closure. Repeat for each new member. The family obtained in countably many steps is countable. Its union is open, and every basis member meeting it belongs to the family. Hence each point outside has a basis neighbourhood disjoint from the union. The union is closed as well, so connectedness gives all of $Y$. The family therefore contains every basis member.
\end{proof}

\lead{A map of a punctured disc}
The first component of $P$ in \eqref{puncture} omits zero. We need a disc map that remains onto after puncturing. Over each critical value the slit removes a double preimage.

\begin{lem}\label{slit}
For each integer $m\ge1$ there is a locally biholomorphic $h:\D\to\D$ whose restriction to $\D^*$ takes every value at least $m$ and at most $m+2$ times. It takes zero exactly $m+1$ times on $\D^*$.
\end{lem}
\begin{proof}
Put $n=m+2$, $R(z)=z^n-nz$ and $U=\{|R|<n\}$. Every component maps properly onto $n\D$ and so contains a zero. The radial segments $t\zeta$, where $\zeta^{n-1}=1$ and $0\le t\le n^{1/(n-1)}$, join all the zeros to the origin in $U$, since $|t^n-nt|\le n-1$. Thus $U$ is connected. The critical points $\zeta$ are simple, with distinct values $-(n-1)\zeta$. It follows that $\partial U$ is a smooth compact regular level. An inner boundary curve is impossible by the maximum principle applied to $R$ inside the curve. Hence $U$ is a Jordan domain.

From each critical value draw the radial segment out to $-n\zeta$. Of the two lifts beginning at $\zeta$ choose one. Away from the initial point the segment contains no critical value, so the lift continues to the boundary by properness and local inversion. These simple arcs are disjoint, since their images are disjoint. They miss every zero. Slit $U$ along the chosen arcs, removing their interior tips as well. The remaining domain $U'$ is simply connected. Indeed successively cutting a disc along disjoint smooth arcs from the boundary to interior points leaves it connected, and the complement in the sphere stays connected.

Choose a Riemann map $\psi:\D\to U'$ with $\psi(0)=0$ and take $h=R\circ\psi/n$. All critical points have been removed. Above a regular value the cuts remove at most one preimage. Above a critical value they remove the double point and leave the other $n-2$ simple preimages. Above zero they leave all $n$. Deleting the origin from the parameter disc removes just one of these last preimages.
\end{proof}

\begin{thm}[Connected manifolds]\label{manifold}
Let $M$ be a connected complex $d$-manifold with $d>0$. For every integer $m\ge1$ there is a surjective local biholomorphism $g:\D^d\to M$ with $\Aut(g)=\G$ and
\begin{equation}\label{bound}
 m\le \#(g^{-1}(y)/\G)\le (m+2)L_d,\qquad
 L_d=(2d+1)4^d+2 .
\end{equation}
The lower inequality is strict at some $y$.
\end{thm}
\begin{proof}
By Fornæss and Stout \cite{A-spread}, with the bound recalled in \cite[pp.~24--25]{A-balls}, choose a surjective local biholomorphism $F:\D^d\to M$ of valence at most $L_d$. Put
\[
           F_0(z,z')=F(h(z),z'),\qquad g=F_0\circ P .
\]
By Lemma~\ref{slit}, each point of $F^{-1}(y)$ gives $m$ to $m+2$ points of $F_0^{-1}(y)$ with $z\ne0$. Each lifts under $P$ to one $\G$-orbit. This gives \eqref{bound}, with at least $m+1$ orbits above $F(0,0)$.

To rule out further symmetries we use finite valence as in \cite[Lemma~5]{A-early}. A symmetry fixing a point is the identity by local inversion and connectedness. Thus for fixed $t$ distinct cosets $\G\sigma$ in $\Aut(g)$ give distinct $\G$-orbits of $\sigma(t)$ over $g(t)$. By \eqref{bound} two powers of $\sigma$ lie in the same coset, so $\sigma^r=\tau^k$ for some $r>0$ and $k\in\Z$.

Every finite-order automorphism of a polydisc has a fixed point. In fact it permutes coordinates and acts by disc automorphisms in the individual coordinates \cite{A-rudin}. On each cycle the return map has finite order and fixes a point of the disc. Propagating that point round the cycle gives the required coordinates. Thus $k=0$ gives $\sigma=\id$.

Suppose $k\ne0$. Since $\sigma$ commutes with $\tau^k$, its permutation preserves the first coordinate, the only one moved by $\tau^k$. Its first factor in the $w$-coordinate fixes infinity, the unique boundary fixed point of translation by $k$. It has the form $w\mapsto aw+b$ with $a>0$, $b$ real. Commutation gives $a=1$. Hence $\sigma$ descends through $P$ to a rotation in the first factor times a polydisc automorphism in the others. Filling in $z=0$ extends this map to an automorphism $\rho$ of the full polydisc with $\rho^r=\id$. The identity $F_0\rho=F_0$ extends across $z=0$. The fixed point argument and local inversion for $F_0$ give $\rho=\id$. Thus $\sigma$ is a deck transformation of $P$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{places}]
Apply Theorem~\ref{manifold} to $Y$ with $m=1$. Since $\pi$ is locally an embedding, the germ of $p$ at $t$ has image germ precisely $g(t)$. Any symmetry of $p$ preserves that germ, so it preserves $g$. The reverse inclusion is immediate. We can take $B_d=3L_d$.
\end{proof}

For the fixed cyclic action the sharp universal bound in place of $(m+2)L_d$ is $m+2d$ \cite[Thm.~14.1, $K=\{0\}$]{A-orbit}. For a product of Fuchsian groups see \cite[Thm.~14.1]{A-valence}. Sharpness for continuations of embedded germs alone remains a separate question.

\section{Systems of equations}\label{equations}
A germ may continue beyond the domain of its equation. For a fixed system we require every parameter to give a solution in the given open set.

Even an infinite family of holomorphic equations on a common open set has a locally analytic zero set. At a zero, local Noetherianity gives a finite subfamily generating the ideal of germs there. Shrink so that its zero set has only the finitely many irreducible components through that point. Each remaining function vanishes near the point on each component, hence throughout it by the identity theorem.

\begin{thm}\label{systems}
Let $X$ be a closed analytic subset of an open set in $\C^n$, with its reduced structure. Put $R=X_{\reg}$. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A holomorphic map of a nonempty connected domain in a finite-dimensional complex vector space into $X$ meets every point of $R$.
\item $R$ is nonempty and connected.
\item $X$ is the image of a single polydisc under a holomorphic map.
\end{enumerate}
Under these conditions, for $d=\dim X>0$ and each integer $m\ge1$, one can take the polydisc $\D^d$ and the group $\G$ of \eqref{puncture} as the full symmetry group. Every parameter over $R$ has rank $d$ and the bounds \eqref{bound} hold over $R$.
\end{thm}

\begin{proof}
The smooth locus is dense. The irreducible components of $X$ are closed analytic subsets and form a locally finite family. Their smooth parts away from the other components are precisely the components of $R$. Indeed, the regular locus of each irreducible component is connected and remains so after deletion of a proper analytic subset \cite{A-demailly}.

Under (i) choose a smooth value. The preimage of its unique irreducible component is analytic and contains a neighbourhood of a parameter over this value, hence the whole connected source. Since every component of $R$ is met, there is only one. This proves (ii).

Under (ii) the space is irreducible. If $d=0$ it is one point. Otherwise take a resolution $\rho:Z\to X$ with $Z$ connected, proper over $X$ and isomorphic over $R$ \cite{AT-bm}. Apply Theorem~\ref{manifold} to $Z$ and use $\rho g$. This map is onto. Any symmetry preserves $g$ over $R$ by injectivity of $\rho$ there and hence everywhere by the identity theorem. Rank and orbit counts over $R$ are unchanged. This proves (iii), which implies (i).
\end{proof}

For the empty set all three conditions fail. For a reducible set one may apply the theorem separately to its irreducible components. A given analytic system with zero set $X$ vanishes identically after substitution. For the question on simultaneous equations in \cite[p.~8]{A-yang}, let a polynomial system generate an ideal $I$ in $\C[x_1,\ldots,x_n]$ with nonempty irreducible zero set in $\C^n$ of positive dimension. Substitution embeds
\[
              \C[x_1,\ldots,x_n]/\sqrt I\ \longrightarrow\ \oo(\D^d)^\G.
\]
By surjectivity the kernel of substitution on polynomials is the vanishing ideal of $X$, hence $\sqrt I$ by the Nullstellensatz. The argument gives no bound on the singular fibres. Finer conditions on those fibres are treated in \cite[Chs.~4--6 and 15--20]{long}.

\lead{Curves}\phantomsection\label{curves}
For a reduced irreducible curve one may take its normalization $S$ in place of the resolution. A point of $S$ over a singular point specifies a local branch. The Poincaré--Koebe theorem \cite{A-poincare,A-koebe,A-saint} gives a universal covering $p_0:\Omega\to S$ by the sphere, plane or disc. Pulling back the coordinate functions gives a parameter on every branch, including at a singular centre. On a projective curve use the meromorphic coordinate ratios. They determine the projective map by continuation. Every fibre over $S$ is a single orbit. A symmetry of the composite preserves the lift to $S$ on the smooth part and therefore everywhere. This is the covering interpretation of uniformization \cite{A-poincare,A-weyl}.

\lead{Continuation of a curve branch}
We can continue irreducible reduced curve germs, even singular ones, without a common global equation. At a cusp the normalization still gives a local coordinate although the ambient map fails to be an immersion. For the distinction between an analytic element and its position see Poincaré \cite[Sections 2 and 9]{A-poincare} and Koebe \cite[pp.~191--193]{A-koebe}.

Normalize a sufficiently small irreducible representative of a germ in \(\C^n\). After shrinking, the normalization is a disc with one point over the centre and is biholomorphic off that point onto the punctured representative \cite[II, Example 4.27]{A-demailly}. Label each point of the image by the germ of this representative there. Use the discs as charts, identifying two points precisely when their positions and germs agree. Agreement of germs gives agreement on a neighbourhood. The change of parameter is holomorphic by uniqueness of normalization \cite[II, Lemma 7.11]{A-demailly}.

Distinct irreducible curve germs at one point have isolated intersection there, so their labelled charts separate after shrinking. Projection separates different positions. The second-countability argument of Lemma~\ref{A-l:space} applies to each component, since the boundary of a small closed parameter disc projects away from the position of its centre. Each component is thus a Riemann surface. Pull back its position coordinates to its universal cover. Some coordinate is nonconstant, so the cover is the plane or the disc. Its deck orbits are exactly the fibres over the normalized places.

\clearpage
\subsection{Continuing an equation and continuing its solutions}\label{newforms}
Poincaré \cite[p.~112]{p1883} starts with a multivalued analytic function and seeks single-valued expressions for both variables. The entry \emph{Uniformization} \cite{A-ency} considers a convergent power series together with all its analytic continuations. Continuing the equation and continuing a solution can give different sets of points. At the origin take
\[
                        P(z,w)=\frac{w-z}{1-z}.
\]
The solution germ continues to the entire line $w=z$. There is no holomorphic element of $P$ at $(1,1)$, since $P$ tends to zero along $w=z$ and to one along $w=1$.

\lead{The equation}
Let $P$ be a holomorphic germ in $n$ variables, possibly a finite tuple of germs. Let $E$ consist of all its simultaneous continuations by overlapping holomorphic elements in the original variables. A point $e$ of $E$ specifies a position $\rho(e)$ and a germ there. Representatives on balls give charts in which $\rho$ is the identity. Distinct elements over the same position separate by the identity theorem on a common ball. The countability proof of Lemma~\ref{A-l:space} applies to $\rho$. Thus $E$ is a connected manifold, and evaluation $e\mapsto e(\rho(e))$ is holomorphic. Write $Z$ for its reduced zero set. A point of $Z$ records which continuation of the equation is being solved.

\begin{variant}[All continued holomorphic elements]\label{marked}
Every irreducible component $C$ of $Z$ of positive dimension $d$ admits a holomorphic surjection $H:\D^d\to C$ with $\Aut(H)=\G$. The single-valued tuple $\rho H$ is invariant under $\G$ and solves the indicated element of the equation locally at every parameter. Every smooth local branch of $C$, including one at a singular point, occurs as an image germ in the corresponding chart. A connected complex manifold can map holomorphically onto $Z$ with its equation germs precisely when $Z$ is nonempty and irreducible. A zero-dimensional component uses one point.
\end{variant}

\begin{proof}
Normalize $C$ and resolve the normalization by a map which is an isomorphism on its smooth locus \cite[II, \S7]{A-demailly} \cite{AT-bm}. Apply Theorem~\ref{manifold} to the resulting connected manifold. The composite $H$ is onto. Over $C_{\reg}$ both modifications are isomorphisms, so the argument of Theorem~\ref{systems} gives the full symmetry group of $H$. A fibre of the normalization has one point per local irreducible branch. Over a smooth branch its germ maps isomorphically to that branch, and the resolution is unchanged there. Local inversion now gives the claimed image germ. This choice of resolution gives the same refinement for a fixed analytic set in Theorem~\ref{systems} and Corollary~\ref{AT-equations}. The necessity of irreducibility follows by pulling back components as in Theorem~\ref{systems}.
\end{proof}

After projection, the group can enlarge. For $P(z,w)=(\log z)(w-z)$ near $(1,1)$, take $\rho(t,w)=(e^t,w)$. The continued equation is $t(w-e^t)=0$. On the component $w=e^t$ the identity parameter $t$ distinguishes all elements. The tuple $(e^t,e^t)$ has period $2\pi i$. The partial derivatives of all orders, including order zero, are holomorphic functions on $E$. Their values determine the equation germ by its Taylor series.

Since $\rho$ is locally biholomorphic, each local branch of $C$ projects to an irreducible solution germ. We may continue this germ even where the defining equation stops, as in the example at the beginning of this section.

\lead{Ramification of the equation}
Continuing the graph of $P$ as an analytic set allows branching over the original variables. On the normal space of graph branches in Proposition~\ref{allbranches} the value coordinates are holomorphic. For each component of their common zero set, use the normalization and resolution argument in the proof of Proposition~\ref{marked}. The label is a graph branch and the symmetry assertion concerns the labelled zero set. For $P(z,w)=\sqrt z-w$ near $(1,1)$ the graph with value $v$ continues as $(v+w)^2=z$. Its zero section includes $(0,0)$, where $P$ has no holomorphic element.

\lead{The solution branches}
A branch is an irreducible reduced analytic germ of dimension $d$, possibly singular. Continue it through small pure-dimensional representatives, choosing a local branch at each point. To specify the branch represented by a tuple $p$ at $p(t)=x$, put
\[
               I_t(p)=\{a\in\oo_x : a\circ p=0\text{ near }t\}.
\]
Here $\oo_x$ denotes ambient holomorphic germs at $x$. The equations in $I_t(p)$ distinguish branches even when the image of a neighbourhood of $t$ contains no neighbourhood of $x$ in the branch.

\begin{variant}[Continuation through singular branches]\label{allbranches}
For each connected continuation of branches of dimension $d>0$ in $\C^n$ there is a holomorphic tuple on $\D^d$ with full symmetry group $\G$ which represents every branch. At a parameter representing a branch $b$, the ideal $I_t(p)$ equals its vanishing ideal. At a smooth branch the local image germ is $b$ itself.
\end{variant}
\begin{proof}
Use normalizations of small pure-dimensional representatives as charts on the set of branches. The normalization fibre at a point indexes exactly the irreducible germs there \cite[II, Lemma~7.11 and Theorem~7.12]{A-demailly}. Where two charts give the same branch, shrink to its common local representative. Uniqueness of normalization identifies open neighbourhoods of the corresponding points, compatibly on triple overlaps.

Different germs at a common position have intersection of dimension less than $d$ after shrinking. Their charts therefore separate, since a common branch anywhere in that neighbourhood would have dimension $d$. Different positions separate by projection. For second countability repeat the argument of Lemma~\ref{A-l:space}. The only change is to choose a compact neighbourhood of a given label whose boundary projects away from its position. This is possible since its fibre in a normalization chart is discrete. Each connected component $S$ is thus a normal complex space with a holomorphic position map $\pi$, finite as a map germ at every source point. Its global fibres can be infinite. For instance, $t\mapsto(\sin t,t\sin t)$ gives distinct smooth germs at the origin with slopes $k\pi$ at $t=k\pi$, $k\in\Z$.

Resolve $S$ by $r:M\to S$, unchanged on $S_{\reg}$. Take $g:\D^d\to M$ from Theorem~\ref{manifold} and put $p=\pi r g$. For $b=rg(t)$ choose a small irreducible representative of $b$. The composite maps a neighbourhood of $t$ into it. Conversely every sufficiently small neighbourhood of $t$ contains an open piece mapping biholomorphically to an open part of the smooth locus of that representative. Indeed the normalization and the resolution are isomorphisms there, and this part is dense upstairs. An equation vanishing on the image therefore vanishes on the representative by the identity theorem. This proves the ideal assertion. For a smooth branch both modifications are locally isomorphisms.

Every symmetry of $p$ preserves the position and the ideal, hence the label $rg(t)$. Over $S_{\reg}$ it preserves $g$ and so does everywhere. This proves the full group assertion.
\end{proof}

\lead{Graph coordinates and poles}
Fix the independent variables and take the smooth places where projection onto them is locally invertible. Apply Theorem~\ref{manifold} to the component of the initial graph. On suitable inverse charts the tuple $(u,v)$ recovers each continued germ $k$ by $v\circ u^{-1}=k$. For instance, $u=v^2$ is smooth at $(0,0)$ but fails to be a regular graph of $v$ over $u$ there, since the projection has zero derivative.

Reciprocal charts give the same place construction in $(\PP^1)^n$, with a common parameter for all finite and infinite coordinates \cite[\S2, pp.~4--8]{A-poincare}. See also \cite[Ch.~2, \S5]{long}.

\clearpage
\subsection{Which positions can one parameter attain?}\label{positions}
Proposition~\ref{marked} retains the equation germ. If only the set of solutions matters, projecting away that germ can change the answer. Near $(1,0)$ take
\[
             P(z,w)=(\log z)(\log z-2\pi i).
\]
In the coordinates $(s,w)$ with $z=e^s$ the zero set consists of two disjoint lines. Their projections coincide. One tuple $(1,t)$ on $\C$ attains the whole projected line, although one connected manifold cannot map onto the two labelled lines.

\lead{An exact test without the equation label}
Let $A\subseteq\C^n$ have at least two points. In the space of irreducible curve germs of Section~\ref{equations} take those with a representative contained in $A$. This is an open subset, since any such representative supplies smaller ones at nearby points in the normalization chart. Then $A$ is the exact image of a connected Riemann surface under a holomorphic map if and only if one component of this open subset projects onto $A$.

Indeed, a nonconstant map from a surface has an isolated fibre germ at each parameter. Its local image is an irreducible analytic curve germ by the finite mapping theorem. Locally the map lifts to the normalization of that germ, where it is open. The labels therefore vary continuously and belong to one component. Conversely take the universal cover of the component and project. The resulting fibres over labels are single deck orbits. A symmetry of the projected tuple preserves its local image germs, so it belongs to this deck group. Alternatively Theorem~\ref{manifold} gives a disc parametrization with the fixed cyclic group. None of these conclusions requires the projected positions to carry the topology of the branch surface.

\lead{The number of orbits over a singular point}
Suppose $X$ is a reduced irreducible curve, $\nu:S\to X$ its normalization and $R=X_{\reg}$. Over each singular point choose any subset of the branches, possibly empty. Adjoin the selected points to $\nu^{-1}(R)$ to form $W$. The deleted set is closed discrete, so $W$ is open and connected. The universal cover of $W$ followed by $\nu$ realizes precisely the choices, with one orbit per retained branch. A symmetry preserves the lift on the dense inverse image of $R$ and thus everywhere. In particular any subset of $X\sm R$ can be the exact set of solutions attained only as limits, while the other fibres are single orbits. Choose just one branch at each singular value to be attained.

More generally, on one normalized component the possible nonconstant images with freely chosen Riemann surface as source are $\nu(W)$ for connected nonempty open $W$. This follows from the same local lifting and openness argument. Properness of $\nu$ gives the set of limit-only values in $X$ as
\[
                       \nu(\overline W)\sm\nu(W).
\]
At a node the order of these operations matters. If we delete just one of the two points in the normalization, its projection is still attained at the other. See \cite{oldcurves} and \cite[Chs.~4, 6 and 9]{long}.

\lead{When the source and its action are fixed}
Let $G$ act effectively by biholomorphisms on a connected Riemann surface $U$. A nonconstant invariant map forces proper discontinuity by the graph argument of Theorem~\ref{pairclasses} in surface charts. Under this condition the normalized image $W$ occurs exactly when the quotient surface $U/G$ maps holomorphically onto $W$. Indeed the lifted map descends in a quotient chart by expanding in powers of the local quotient coordinate. The converse follows by composition. For instance, if $U/G$ is compact and $W=\C/\Lambda$ is a torus, the exact condition is a nonzero holomorphic differential on $U/G$ with periods in $\Lambda$. Pull back $dz$ for necessity and integrate modulo $\Lambda$ for sufficiency. A nonconstant map of compact connected surfaces is onto. See \cite[Ch.~9, Thms.~1.1--1.2]{long} for the other cases, including the interpolation test for hyperbolic $W$.

\clearpage
\subsection{Prescribing the exceptional set in any dimension}\label{prescribed}
Let $X$ be the solution set of a system as in Theorem~\ref{systems}. Choose a component $M$ of $X_{\reg}$ of dimension $d>0$. Put $Z=\overline M^{\,X}$ and let $\nu:N\to Z$ be its normalization. We require the image of one connected $d$-dimensional manifold to contain $M$, to hit every point of $H\subseteq X$ and to avoid $K\subseteq X$. Every such image is contained in $Z$ by the component argument of Theorem~\ref{systems}. In particular its closure in $X$ is exactly $Z$.

\lead{Simultaneous prescription}
Put $M'=\nu^{-1}(M)$ and
\[
    O_K=\operatorname{int}_N(N_{\reg}\sm\nu^{-1}(K)),\qquad
    D=H\sm\nu(O_K).
\]
We use the exact image theorem in \cite[Ch.~5, \S\S4--6]{long}. For source files see \cite{exacts}. The prescription is possible precisely when $M\cap K=\varnothing$ and $D$ is covered by projections of countably many embedded complex manifold patches of dimension at most $\max(0,d-2)$ contained in
\[
                          N\sm(M'\cup\nu^{-1}(K)).
\]
A patch has local holomorphic inverse coordinates. It may meet $O_K$, since only its projection is used to cover $D$. The same test applies with source $\D^d$, full group $\G$ and between $m$ and $m+2d$ orbits over every point of $M$, for any prescribed integer $m\ge1$.

Indeed the image theorem describes the possible images as $\nu(B)$, where $B$ contains an open set $O$ with $M'\subseteq O\subseteq N_{\reg}$ and $B\sm O$ is covered by such patches in $B\sm M'$. If the map omits $K$, then $O\subseteq O_K$. Thus every point of $D$ needs a lift on a patch. Conversely take $B$ to be $O_K$ together with the proposed patches. Applying the theorem to this $B$ gives the desired map. For a prescribed exact image $A\supseteq M$ take $H=A$ and $K=X\sm A$.

For a surface the patch condition reduces to countability. The complete test is
\[
       H\subseteq Z,\qquad (M\cup H)\cap K=\varnothing,\qquad
       H\sm\nu(O_K)\ \text{countable}.
\]
In fact one can choose one lift per remaining point. For curves the first two conditions suffice by Section~\ref{positions}. In any dimension they suffice when $H$ is countable or $K$ is relatively closed in $X$. In the latter case the remaining lifts may be taken on the singular locus of $N$, which has codimension at least two and is a countable union of manifold patches after stratification and restriction away from $\nu^{-1}(K)$.

\lead{Unavoidable exceptions}
Assume the prescription is possible. The intersection of all admissible images is $M\cup H$ and their union is $Z\sm K$. The map attaining a given point may depend on that point. Indeed one can remove a point outside $M\cup H$ by intersecting $B$ with the inverse image of its open complement. One can add a point of $Z\sm K$ by adjoining a single lift if needed. Thus the points of $X$ which every such map approaches and omits are precisely $Z\cap K$. With no prescribed omissions there are none.

\lead{A singular line}
Take $X=\{(x,y,z):y^2=x^3\}$, with singular line $L=\{x=y=0\}$. One may omit any single point of $L$. But let $K$ be a countable dense subset of $L$ and ask for the exact image $X\sm K$. The normalization is $(t,z)\mapsto(t^2,t^3,z)$. Taking the interior upstairs removes the whole line $t=0$. Thus $L\sm K$ is an uncountable set of remaining values, and the surface test fails.

The obstruction can also be seen directly. For a map from a connected smooth surface whose image meets the regular locus and avoids $K$, the inverse image of $L$ is a proper analytic subset. On each irreducible curve component the $z$-coordinate is constant, since otherwise its open image would meet $K$. There are at most countably many components and isolated points.

\clearpage
\subsection{Automorphic functions at the punctures}\label{ends}
The entry \emph{Automorphic function} \cite{A-ency} discusses an additional requirement on the quotient. Meromorphic extension to a compactification is a restriction on the functions as well as on the source. For example, the quotient by the cyclic group in \eqref{puncture} is $\D^*\times\D^{d-1}$. It cannot be the complement of an analytic subset of a compact normal complex space. Its bounded coordinate functions would extend across that subset by the removable singularities theorem and would be constant.

\lead{An exact image criterion}
Let $A\subseteq\C^r$ contain at least two points. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A$ is the image of a holomorphic tuple on $\D$ invariant under a torsion-free discrete group. The quotient of $\D$ by this group is a compact Riemann surface with finitely many punctures, and the descended functions extend meromorphically to the compact surface.
\item $A$ is an irreducible affine algebraic curve with at most finitely many points removed.
\end{enumerate}

Indeed the extended functions define a holomorphic map of the compact surface into $\PP^r$. At a pole multiply all homogeneous coordinates by a local parameter to the largest pole order. The image is an irreducible projective algebraic curve by the proper mapping theorem and Chow’s theorem \cite[II, (8.8) and (8.10)]{A-demailly}. Removing the punctures loses at most finitely many affine values.

Conversely, normalize the projective closure and delete all points above infinity and the omitted affine points. The remaining surface $S$ maps onto $A$. Its coordinates extend meromorphically to the compact normalization. If the universal cover is $\D$, use its deck group. Otherwise $S$ is $\C$ or $\C^*$ by Section~\ref{A-s:triples}, since $S$ is noncompact. Such an identification extends to the punctures. Indeed a homeomorphism of surfaces with finitely many punctures identifies their ends, and the extensions are holomorphic in local charts by removability.

For $S=\C$ or $\C^*$ we need a surface covered by the disc that still maps onto $S$ after the critical points are removed. Put
\[
 R(t)=t^3-3t,\qquad T=R^{-1}(S)\sm\{1,-1\}\subset\C.
\]
Then $R:T\to S$ is a surjective local biholomorphism. The only critical values are $\pm2$, each with a remaining simple preimage. The surface $T$ is a sphere with at least three punctures. Compose its disc cover with $R$ and the map to $A$. The functions on $T$ extend meromorphically because $R$ is rational.

In all cases the chosen deck group is the full symmetry group of the tuple. A symmetry preserves its map to $S$ over the dense smooth part of the affine curve and hence everywhere. In the cubic construction it must preserve the map to $T$ over $2$, where there is only one possible value. Local inversion there and the identity theorem give equality throughout. Over a general point of $S$ this construction has three orbits. A disc covering of $\C$ or $\C^*$ itself would contradict the universal covering theorem.

\lead{Allowing ramification instead}
For $S=\C$ or $\C^*$ take the smooth compact model of $y^2=\prod_{j=1}^6(x-j)$, of genus two. Delete the points above the complement of $S$ in the sphere. The disc covers this punctured curve. The lifts of the involution $y\mapsto-y$ together with the deck transformations act properly discontinuously, being a finite extension of the deck group. Over $S$ each ordinary or ramified fibre is one orbit. Distinct branches at one position of $A$ can still give distinct orbits. The coordinates on $S$ still extend to the compactification. Now every representative over a branch value is critical.

\clearpage
\section{All regular covering triples of a Riemann surface}\label{A-s:triples}
For a Riemann surface \(S\) the definition in \cite{A-ency} asks for all triples \((D,p,G)\), where \(D\) is a domain on the sphere and \(p:D\to S\) is a regular holomorphic covering with deck group \(G\). For example, take \(S=\C^*\). The exponential map gives one triple. The maps \(z\mapsto z^n\) on \(\C^*\), \(n\geq1\), give all the others up to isomorphism over \(S\). More than one domain can represent the same covering.

\lead{The three universal coverings}\phantomsection\label{models}
By the classical uniformization theorem \cite{A-ency,marden}, the universal cover is the sphere, the plane or the disc. The sphere covers only the sphere. The plane covers precisely the plane, the punctured plane and the complex tori of dimension one. All remaining surfaces have the disc as universal cover.

Indeed the universal covering group acts freely. Every nonidentity Möbius map of the sphere has a fixed point. On the plane every fixed-point-free automorphism is a translation. A discrete subgroup of the translation group has rank zero, one or two, giving the plane, the punctured plane by exponentiation, or a torus. Conversely these quotients have the plane as universal cover. The Poincaré--Koebe theorem now gives the remaining case. The disc group is torsion-free since every finite-order disc automorphism fixes a point. Uniqueness of the universal cover gives conjugacy of its deck group under a change of the standard coordinate.

\lead{The topological test}
For surfaces of finite type Maskit describes the defining subgroups of planar regular coverings as the normal closures of powers of pairwise disjoint simple closed curves \cite{A-maskit,A-ency}. Our test for genus zero uses finite subgraphs and applies also to surfaces of infinite type. We then give formulas for all the domains and covering maps.

Fix a base point \(o\) and put \(\Lambda=\pi_1(S,o)\). Use a countable locally finite triangulation with \(o\) a vertex. Choose a path \(a_v\) from \(o\) to each vertex \(v\), taking \(a_o\) constant. Products of paths are in order of travel. For an oriented edge \(e:v\to w\), put
\[
                        l_e=[a_v e a_w^{-1}]\in\Lambda .
\]
For \(N\lhd\Lambda\) form a graph with vertices \((v,c)\), \(c\in\Lambda/N\). Above \(e\) put an edge from \((v,c)\) to \((w,c\,\overline{l_e})\). Reversing \(e\) reverses this edge. The orientation of \(S\) gives a cyclic order at each vertex.

For a finite connected subgraph \(K\) with at least one edge, restrict the cyclic orders to the edges in \(K\). Write \(v(K)\) and \(e(K)\) for its numbers of vertices and unoriented edges. To calculate \(b(K)\), follow an oriented edge, reverse it at its endpoint and take the next edge there in the cyclic order. Count the cycles of this permutation on the \(2e(K)\) oriented edges. For instance, for a tree there is one cycle. The test is
\begin{equation}\label{A-e:planar}
                 v(K)-e(K)+b(K)=2 \qquad\text{for every such }K .
\end{equation}

\begin{thm}\label{A-t:triples}
The isomorphism classes of regular covering triples of \(S\) over \(S\) are in bijection with the normal subgroups \(N\) passing \eqref{A-e:planar}. Their groups are \(\Lambda/N\). Failure is witnessed by finitely many membership and nonmembership tests in \(N\). In particular, if membership of each element of \(\Lambda\) eventually agrees with its membership in \(N\) along a sequence of passing subgroups, then \(N\) passes.
\end{thm}
\begin{proof}
Write \(S_N\to S\) for the connected covering associated to \(N\). It has a unique complex structure making the covering holomorphic. The graph just constructed is its lifted one-skeleton, with the cyclic orders inherited from the surface. This follows by labelling an endpoint above \(v\) by the class of its path from \(o\) followed by \(a_v^{-1}\).

A closed regular neighbourhood of \(K\) is obtained from one disc per vertex and one band per edge. Its Euler characteristic is \(v(K)-e(K)\). The boundary curves follow precisely the permutation used to define \(b(K)\), by following one side of each band and turning along the next vertex disc. Capping the boundary circles gives a closed orientable surface of genus \(g\), where
\[
                   2-2g=v(K)-e(K)+b(K).
\]
Thus any \(K\) failing the test prevents planarity.

Conversely, a surface of positive genus contains two oriented simple closed curves with intersection number one. Only finitely many lifted triangles meet the curves. Push the curves to the edges by radial projections in these triangles from interior points off the curves. This is a homotopy in the surface. Their homology classes now have representatives in the regular neighbourhood of a finite connected graph \(K\), adding a connecting path of edges if necessary. Their intersection number in the neighbourhood is still one, since transverse perturbations can be made in its interior. On a genus zero surface every compact cycle has zero intersection with every other one. This contradicts \eqref{A-e:planar}.

A compact orientable surface of genus zero is a sphere. In the noncompact case it is homeomorphic to a domain on the sphere by Richards’ classification \cite{A-richards}. By Koebe’s general uniformization theorem it is conformally such a domain \cite{A-hilprobs,A-koebe10}. This step distinguishes the test for the covering surface from a choice of its coordinates. The classification of regular covers \cite[\S1.3]{A-hatcher} now gives the asserted bijection. An isomorphism over \(S\) is holomorphic by local inversion and conjugates the deck groups.

Finally, choose word representatives for the finitely many cosets in a failing graph. The indicated incidences require finitely many equalities of cosets, and distinct vertices above the same base vertex require finitely many inequalities. Each comparison tests one element for membership in \(N\). The cyclic orders are read downstairs. Any subgroup giving these same answers has a copy of the failing graph, with the same restricted orders. Extra edges do not affect the test on this subgraph.
\end{proof}

For the torus \(S=\C/L\), with \(L\) a lattice, subgroups of rank zero and one give respectively the plane and a punctured plane. A subgroup of rank two gives another torus and fails \eqref{A-e:planar}. For a closed surface of genus \(g\geq2\) no subgroup of finite index \(k\) passes, since the covering has genus \(1+k(g-1)\). These conclusions use no choice of planar coordinates.

\lead{A description by paths}\phantomsection\label{A-s:paths}
The subgroup determines the covering up to isomorphism. To specify the domain and map as well, start with the path construction of the universal cover \cite[§1.3, pp.~63--67, 71]{A-hatcher}. Let \(X\) consist of paths starting at \(o\), up to homotopy with fixed endpoints, and let \(q:X\to S\) take a path to its endpoint. The neighbourhoods of a class are obtained by continuing the path in a coordinate disc about its endpoint. Over a disc two such sections either agree or have disjoint images. They cover its inverse image. This gives the universal covering. Indeed the initial segments of a path give a path to its class in \(X\), and a loop at the constant path projects to a null-homotopic loop by the definition of its endpoint in \(X\). The null homotopy lifts. The action of \(\Lambda\) is by putting a loop before a path.

Take \(N\lhd\Lambda\) and a function \(h:X\to\widehat{\C}\). There are two requirements on \(h\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item Near each \(x\), in one of the sphere coordinates \(w,1/w\), the function \(h\) is \(f\circ t\circ q\), where \(t\) is a chart at \(q(x)\) and \(f\) is a holomorphic germ with nonzero derivative at \(t(q(x))\).
\item For \(x,y\in X\), \(h(x)=h(y)\) if and only if \(y=nx\) for some \(n\in N\).
\end{enumerate}
\begin{thm}[Classification by paths]\label{paths}
All the triples are given by
\[
 D=h(X),\qquad p(h(x))=q(x),\qquad
 G=\{h(x)\mapsto h(\lambda x):\lambda\in\Lambda\}.
\]
Two functions give the same triple if and only if one is obtained from the other by precomposition with an element of \(\Lambda\). The triples are isomorphic over \(S\) if and only if their subgroups \(N\) agree.
\end{thm}

\begin{proof}
By (i), \(h\) is open and locally biholomorphic. By (ii), \(p\) is well defined. Choose a section \(s\) of \(q\) over a coordinate disc. The sections \(h\lambda s\) of \(p\) cover its inverse image. If two agree at one point, (ii) and uniqueness of lifts give \(\mu=n\lambda\) for their two indices \(\lambda,\mu\) and some \(n\in N\). They therefore agree throughout. Thus \(p\) is a holomorphic covering. Normality makes the displayed action well defined. It is transitive on each fibre and has kernel \(N\). A deck transformation is determined by its value at one point, so these are all of them.

Conversely, given a triple, lift \(q\) through \(p\). The lift \(h\) is onto by path lifting in the connected domain \(D\). It satisfies (i) by local inversion. Here the inverse of an injective holomorphic germ is holomorphic. For instance, away from a possible isolated zero of the derivative this follows by the inverse function theorem, and at that point by removability for the continuous inverse. If \(h(x)=h(y)\), take \(\lambda\) carrying \(x\) to \(y\). The lifts \(h\lambda\) and \(h\) agree at \(x\), hence everywhere. This proves (ii) for the group of periods of \(h\). For every \(\lambda\), regularity gives \(h\lambda=\gamma h\) for some \(\gamma\in G\), again by comparing values at one point. Thus the group of periods is normal. A loop at \(o\) belongs to this group precisely when its lift to \(D\) closes.

Two lifts to the same triple can be made to agree at one point by precomposition, hence agree everywhere. Finally, equality of the subgroups makes \(h(x)\mapsto k(x)\) a well-defined bijection between the two domains. It and its inverse are holomorphic by (i). Conversely, composition with an isomorphism over \(S\) preserves the periods.
\end{proof}

\lead{The domains and the maps}
Maskit’s theorem gives coordinates in which the group acts by Möbius transformations \cite{A-maskit68,A-maskit74,A-ency}. We give formulas for all coordinates and a test for this property. Use the universal covering \(p_0:\Omega\to S\) and identify \(\Lambda\) with its deck group. If \(\Omega\) is the sphere, every nonidentity Möbius transformation has a fixed point, so \(\Lambda=1\). The only triples are obtained by changing the spherical coordinate by a Möbius transformation. Otherwise take \(\Omega=\C\) or \(\D\).

Choose a holomorphic function \(Q\) on \(\Omega\). Let \(u,v\) solve
\[
       y''+\tfrac12 Qy=0,\qquad
       (u(0),u'(0))=(0,1),\qquad (v(0),v'(0))=(1,0),
\]
and put \(W(z,w)=u(z)v(w)-u(w)v(z)\). For \(N\lhd\Lambda\) retain precisely the functions satisfying
\begin{align}
  &W(z,nz)=0 \quad (n\in N,\ z\in\Omega),\label{A-e:period}\\
  &\min_{K\times L}|W|>0
     \quad\text{if } nK\cap L=\varnothing\text{ for every }n\in N .
       \label{A-e:distinguish}
\end{align}
In the second line take all pairs of closed discs contained in \(\Omega\) with positive rational radii and centres having rational real and imaginary parts. For each such \(Q\) and each Möbius transformation \(T\) put
\[
 \begin{split}
       h(z)&=T([u(z):v(z)]),\qquad D=h(\Omega),\\
       p(h(z))&=p_0(z),\qquad
       G=\{h(z)\mapsto h(\lambda z):\lambda\in\Lambda\}.
 \end{split}
\]

\begin{thm}\label{A-t:coordinates}
These formulas give every triple, including its domain and map. A function \(Q\) satisfying both tests exists precisely for the subgroups in Theorem~\ref{A-t:triples}. With \(S\) and \(p_0\) fixed, two choices give the same triple precisely when the maps \(h\) differ by precomposition with an element of \(\Lambda\). The group \(G\) acts by restrictions of Möbius transformations exactly when
\begin{equation}\label{A-e:mob}
                    Q(\lambda z)\lambda'(z)^2=Q(z)
                 \qquad (\lambda\in\Lambda).
\end{equation}
\end{thm}
\begin{proof}
The solutions are global by the existence and continuation theorem for linear equations on a simply connected domain. The constant Wronskian \(u'v-uv'=1\) gives local univalence, also at poles. In particular \(u,v\) never vanish together, so \(h(z)=h(w)\) exactly when \(W(z,w)=0\). The relation \(\{(z,nz):n\in N\}\) is closed in \(\Omega^2\), by proper discontinuity. A pair outside it lies in a product of the indicated closed discs missing the relation. Thus \eqref{A-e:period} and \eqref{A-e:distinguish} say exactly that \(h\) identifies the orbits of \(N\) and separates distinct orbits. The induced map \(\Omega/N\to D\) is a biholomorphism. Normality gives the action on \(D\) in the display, and the formula for \(p\) is the original covering of \(S\).

Conversely lift \(p_0\) through \(p\) to \(h:\Omega\to D\). This is a universal covering of \(D\). The subgroup of \(\Lambda\) preserving \(h\) is the normal subgroup \(N\) corresponding to \(p\). The Schwarzian derivative
\[
                  \{h,z\}=\frac{h'''}{h'}-\frac32
                                    \left(\frac{h''}{h'}\right)^2
\]
is holomorphic, using \(1/h\) at a pole. Put \(Q=\{h,z\}\). The classical Schwarzian equation \cite{A-nehari,A-dumas} gives \(h=T([u:v])\). Indeed, locally where \(h\) is finite the functions \((h')^{-1/2}\) and \(h(h')^{-1/2}\) form a basis of solutions, as direct differentiation shows. A constant change of basis and analytic continuation give the formula on \(\Omega\). The conditions on \(W\) follow. Together with Theorem~\ref{A-t:triples} this proves the existence assertion.

Two lifts to the same triple agree after precomposing one of them with an element of \(\Lambda\). Choose the element to match their values at one point, using surjectivity of the lift and transitivity over the corresponding point of \(S\), and apply uniqueness of lifts. Conversely such a change preserves \(D,p,G\). Finally every \(\lambda\) is Möbius. By the chain rule the Schwarzian of \(h\circ\lambda\) is \(Q(\lambda z)\lambda'(z)^2\). Two locally univalent maps have the same Schwarzian exactly when they differ by a Möbius transformation, as follows from the same basis calculation. This proves \eqref{A-e:mob}.
\end{proof}

Both tests on \(Q\) can be written using only countably many scalar data. Write \(Q=\sum_{j\geq0}q_jz^j\), with radius at least one for \(\D\) and infinite for \(\C\). The coefficients of either solution are determined by
\[
       2(k+2)(k+1)y_{k+2}=-\sum_{j=0}^k q_jy_{k-j}.
\]
It suffices in \eqref{A-e:period} to use a countable dense set. In \eqref{A-e:distinguish} use a positive rational lower bound on each indicated product, checking only points with rational real and imaginary parts. This suffices by density and continuity of \(W\). These tests are a description of all realizations. They need not stop after finitely many steps.

For an example take \(S=\C^*\), \(p_0(z)=\exp z\) and \(N=2\pi i n\Z\) with \(n\geq1\). The choice \(Q=-1/(2n^2)\) admits \(h(z)=\exp(z/n)\), giving \(p(w)=w^n\). The trivial subgroup instead admits \(Q=0\) and \(h(z)=z\). This recovers the coverings at the start of the section.

\section{A covering over a dense part}\label{densepart}
The covering region may now map onto a proper dense subset of the target. Let $A$ be a nonempty subset of $\C^r$ or $\PP^r$ with its subspace topology. In the general definition of \cite{A-ency}, a triple $(D,f,G)$ consists of a connected domain $D$ in $\C^d$ or $\PP^d$, a meromorphic tuple $f$ on $D$ with values in the ambient space of $A$, and a properly discontinuous group $G$ acting biholomorphically on $D$. There must be a nonempty invariant open set $D_0\subseteq D$ such that
\[
             f:D_0\longrightarrow V\subseteq A,\qquad
             D_0/G\simeq V,\qquad \overline V=\overline A .
\]
Here $V$ is an embedded complex manifold, the map is an unramified holomorphic covering, and $G|_{D_0}$ is its full deck group. The displayed isomorphism is induced by $f$, so $G$ is transitive on each restricted fibre. In affine coordinates a meromorphic tuple means $r$ meromorphic functions, which may have poles outside $D_0$. We call $D_0$ the covering region. Density is required in the target. The region may omit some sheets over $V$. Outside $D_0$ the values of $f$ need not lie in $A$.

\lead{The number of parameters}
The opening formula of the entry uses the same letter for $d$ and $r$. In its conic example $d=1$ and $r=2$. We give the result with both indices free. With $d=r$ local inversion forces $V$ to be open in the ambient space. In particular a variety of positive codimension cannot then have such a covering. With $d=0$ the source is one point and so is $A$.

For $d>0$ put
\[
 A_d=\{a\in A:A\text{ is locally an embedded complex }d\text{-manifold at }a\}.
\]
It is open in $A$. At each of its points take the germ of this embedded manifold. In a projective chart the space of places is defined just as in Section~\ref{attain}.

\begin{thm}\label{dense}
A triple with connected covering region exists precisely when a connected component of $A_d$ is dense in $A$. In this case we may take $D_0=D=\D^d$, $G=\G$ and $V$ conull in that component.

If the covering region may be disconnected, a triple exists precisely when $A_d$ is dense in $A$ and its germs all lie in one connected regular continuation.
\end{thm}
\begin{proof}
A locally compact subspace of a Hausdorff space is open in its closure. Indeed a compact neighbourhood of a point contains a relatively open neighbourhood, hence also the intersection of some ambient neighbourhood with the closure. Apply this to $V$. Since $\overline V=\overline A$, the sets $A$ and $V$ have the same germs along $V$. Thus $V\subseteq A_d$. A connected $V$ lies in one component. Conversely, in a dense component $M$ use the theorem of Fornæss and Stout \cite[Theorem~1]{A-inside} to embed $\D^d$ biholomorphically onto a conull open part of $M$. Precompose with $P$ of \eqref{puncture}. The image loses only a hypersurface, and the deck group is exactly $\G$.

Even when $D_0$ is disconnected, we can continue germs through $D$. Remove from $D$ the poles or indeterminacy of the tuple, then the locus of rank less than $d$. Each deletion of a proper analytic subset preserves connectedness. The remaining immersion continues its local image germs along every path there. In particular all germs from $V$ belong to a single continuation. Each component of $A_d$ meets $V$ by density, so the same holds throughout $A_d$.

Conversely, let $Y$ be the common continuation and take a surjective local biholomorphism $\D^d\to Y$ by \cite{A-spread}. Compose with the position map to get $f$. Around every point of $A_d$ there is an open coordinate ball admitting an inverse sheet in $\D^d$. Take a maximal disjoint family of such balls. Its union is dense in $A_d$ and hence in $A$. Choose one sheet over each ball. Their union maps biholomorphically onto the union of the balls and gives the required region with $G=1$.
\end{proof}

For $d=r$ we have $A_d=\operatorname{int} A$. For a reduced irreducible analytic set of dimension $d$ the smooth locus provides the dense component. For an abstract connected manifold the construction with $P$ works directly. Theorem~\ref{AT-main} will retain attainment of \emph{all} places on the unrestricted domain in dimension at least two.

\lead{Positions of a continuation}
A position map may be one-to-one without being a homeomorphism onto its image in affine space. In the following example even a dense subset of the positions cannot serve as the base of a covering by a complex manifold.

\begin{prop}[Dense covering of positions can fail]\label{AT-badposition}
For each $d\ge1$ a regular analytic germ of dimension $d$ in $\C^{d+1}$ has a full connected regular continuation with a biholomorphic parametrization by $\C^d$. Yet no dense subset of its set of positions, in the ambient subspace topology, is covered by a nonempty complex manifold in the sense of a covering map.
\end{prop}
\begin{proof}
Take real irrational $\alpha>1$ and the germ $y=x^\alpha$ at $(1,1)$, with $d-1$ free coordinates. Its continuation in the nonzero coordinates has parametrization
\[
              (s,v)\longmapsto(e^s,e^{\alpha s},v).
\]
There are no repetitions by irrationality. Each branch continues there by a local logarithm, and the differential identity $x\,\dd y=\alpha y\,\dd x$ holds on every continuation. There are no additional regular germs. Indeed, the equality $|y|=|x|^\alpha$ persists on regular charts by the identity on the nonzero part, which is connected locally after deleting the proper analytic zero sets. At a first point with a vanishing coordinate, both would vanish. Restrict on the smooth germ to a generic complex line in local parameters on which neither vanishes identically. The two positive integer orders would have ratio $\alpha$, which is impossible. At nonzero coordinates the differential identity forces precisely a local power graph times the free coordinates, with the branch fixed by continuation. Hence the display is a biholomorphism to the space of places.

This is also the projected solution set in Proposition~\ref{marked} for $P(x,y)=y-x^\alpha$, with the free variables as above. Its elements are indexed by logarithms $s$ of $x$ since the multipliers $e^{2\pi i k\alpha}$ are distinct. No element extends to $x=0$, since the order there of a nonzero holomorphic solution of $x h'=\alpha h$ would have to be $\alpha$.

In the nonzero coordinates the closure of the position set is the real hypersurface $|y|=|x|^\alpha$, by density of the phases $e^{2\pi i k\alpha}$. At any fixed $x\ne0$ and $v$, only countably many phases occur, so the set contains no relatively open piece of this hypersurface. A space covered by a complex manifold is locally compact, by evenly covered neighbourhoods. A locally compact subspace of a Hausdorff space is open in its closure. Any dense subset of these positions has the same closure there, giving a contradiction.
\end{proof}

\lead{Attainment and the covering for a curve}
For an irreducible curve $X$ with normalization $\nu:S\to X$ take the universal covering $p_0:D\to S$. Then $\nu p_0$ attains every point and every branch. Put $D_0=p_0^{-1}(\nu^{-1}(X_{\reg}))$. Its complement is closed discrete, so $D_0$ is connected and dense. Over $X_{\reg}$ the restricted map is a covering, and the original deck group acts transitively on the restricted fibres. It is the full restricted group by uniqueness of lifts on $D_0$. This gives both conclusions for one map in dimension one. In dimension at least two the covering regions in Theorem~\ref{AT-main} are never dense in the source.

\lead{Extension to a compactification}
Section~\ref{ends} characterizes extension after filling finitely many punctures of a curve quotient. This extra property cannot hold for all analytic relations. Take $w=e^z$. If a nonconstant parametrization descended to functions meromorphic on a compact Riemann surface, $z$ would have a pole. The identity $w=e^z$ would persist away from the poles by continuation, making that pole an essential singularity of $w$, a contradiction.

\lead{Invariant functions}
On a covering region the field identity for a connected covering is
\[
                 f^*\mathcal M(V)=\mathcal M(D_0)^G .
\]
Indeed an invariant meromorphic function descends on each inverse chart, and transitivity makes these descents agree. On the full polydisc the same equality may fail. For the map $g$ of Theorem~\ref{manifold}, choose two parameters above the same point in distinct orbits. Some coordinate of $P$ separates them. This invariant holomorphic function cannot be the pullback of a meromorphic function on $M$. Local inverse charts would make that function holomorphic there and give it two different values.

\section{All triples over a dense part}

The covering over its image does not determine the triple. For example, the
map \(z\mapsto z^m\), \(m\ge2\), with its group of rotations gives the same
covering of \(\C^*\) whether the parameter domain is \(\C^*\) or \(\C\).
We therefore form the quotient of the whole domain. We recover the fibres
with nontrivial stabilizers by completing the ordinary covering locally.
Proper discontinuity means that for two compact sets only finitely many
group elements take the first to meet the second. It allows finite stabilizers. We distinguish the choice of a domain and group from that of
the functions on it, as in \cite{A-pairs}. For further coordinate tests
see \cite[Chs.~26--27]{long}.

Fix \(A\subseteq\C^r\) or \(A\subseteq\PP^r\) and let \(Z=\C^d\) or
\(\PP^d\) be the parameter space. An isomorphism of triples is a
biholomorphism of the domains conjugating the groups and preserving the
meromorphic maps. If the covering region is marked it must also carry
\(D_0\) onto \(D'_0\).

\begin{thm}\label{denseclass}
All marked triples over a dense part of \(A\) are given by the following
data.
\begin{enumerate}
\item Take a connected normal complex space \(X\) of dimension \(d\), a
reduced analytic divisor \(B\), possibly empty, and a normal subgroup
\(N\) of \(P=\pi_1(X^\circ)\), where
\[
        X^\circ=X_{\reg}\sm B,\qquad G=P/N .
\]
Require nontrivial image in \(G\) of a general meridian of each component
of \(B\). Each \(x\in X\) must have a connected open neighbourhood \(U\)
such that the image of \(\pi_1(U\cap X^\circ)\) in \(G\) is finite.
\item On the connected ordinary covering \(p:W\to X^\circ\) given by
\(N\), choose a holomorphic map \(J_0:W\to Z\) satisfying the coordinate
test below.
\item Take a meromorphic map \(h\) on \(X\) to the ambient space of \(A\)
and a nonempty open set \(T\subseteq X^\circ\) on which \(h\) is
biholomorphic onto a dense subset \(V\) of \(A\). If \(T\) is connected,
require that \(\pi_1(T)\to G\) be onto, or that its image be trivial
and \(|G|=2\). If \(T\) is disconnected require \(G=1\).
\end{enumerate}
Let \(q:Y\to X\) be the normal completion of \(p\), finite on each local
piece, and let \(J\) extend \(J_0\). Then \(J\) is an open embedding and
the domain, map, group and covering region are
\[
        D=J(Y),\qquad f=hqJ^{-1},\qquad JGJ^{-1},\qquad
        D_0=J(q^{-1}T).
\]
The region \(D_0\) is connected precisely when \(T\) is connected and
\(\pi_1(T)\to G\) is onto. It is dense in \(D\) precisely when \(T\)
is dense in \(X\).

For isomorphism classes require the existence of \(J_0\) and omit its
choice. Identify the data by isomorphisms \(\alpha:X\to X'\) carrying
\(B,N,T\) to their counterparts and satisfying \(h'\alpha=h\).
For unmarked triples retain the requirement that a suitable \(T\)
exist and omit it in the isomorphism test.
\end{thm}

\lead{Coordinate test}
Use the Euclidean or the Fubini--Study distance on \(Z\). In a countable
connected open basis take all pairs \(O\Subset U\) with the finiteness
property of (1) on \(U\). For each component \(C\) of
\(p^{-1}(U\cap X^\circ)\) put
\[
              L=L(O,U,C)=C\cap p^{-1}(O\cap X^\circ).
\]
Require
\[
       \inf_{u\in L,\,v\in L'}\mathrm{dist}(J_0(u),J_0(v))>0
\]
whenever \(\overline O\) and \(\overline{O'}\) are disjoint, or
\(U=U'\) and \(C\ne C'\). In the affine case require \(J_0\) bounded
on each \(L\). In the projective case, for each \(U,C\) and \(x\in U\)
choose smaller basis sets \(x\in O_1\Subset U_1\Subset U\) so that for
each component \(C_1\subseteq C\) over \(U_1\cap X^\circ\) the image of
\(L(O_1,U_1,C_1)\) is relatively compact in an affine chart. The chart
may depend on \(C_1\).

\begin{proof}
\emph{Completion.}
The complement of a proper analytic subset in a connected normal space
is connected. In particular all the indicated local fundamental groups
are defined up to base paths. Their images act on the ordinary fibre by
translations, so each \(C\) has degree the order of the local image.
The Grauert--Remmert theorem \cite[Exp.~XII, 5.3--5.4]{CP-sga}
extends \(C\) uniquely to a finite normal space \(Y_C\) over \(U\)
with dense ordinary part. On shrinking \(U\), each connected piece
still has connected ordinary part. Uniqueness identifies the restrictions
on overlaps and gives the cocycle identity. Thus the disjoint unions of
the \(Y_C\) glue to \(Y\). Points in one fibre separate in a common
local union, and the countable basis and countable fibres of the
ordinary covering give second countability. The dense open \(W\) is
connected.

The deck action extends by the same uniqueness. It permutes the pieces
over \(U\) transitively. The stabilizer of \(Y_C\) acts simply
transitively on each ordinary fibre in it, hence is finite.
Its quotient is finite and generically one-to-one over the normal
space \(U\), hence is \(U\). Thus \(Y/G=X\). If distinct \(g_i\)
carried \(y_i\to y\) to \(g_i y_i\to y'\), then \(q(y)=q(y')\).
In a common local union the two sequences eventually lie in two fixed
pieces. Only finitely many elements carry one piece to the other.
This proves proper discontinuity.

\emph{Coordinates.}
The closure of each \(L\) in \(Y\) is compact in \(Y_C\) over
\(\overline O\), and compared closures are disjoint. In a finite piece
over \(U\) separate the points over \(x\) by disjoint neighbourhoods.
By properness the whole piece over a smaller \(U_1\) lies in their
union. Each new component therefore lies in one neighbourhood. This
shows both that the projective chart condition is necessary for an
embedding and that any two different points over \(x\) belong to
compared closures, using the same \(U_1\). For distinct base points
take disjoint base closures. Compactness gives all the required bounds
and separations for an embedding.

Conversely the bounds, in the chosen affine charts when needed, give
local holomorphic extensions across \(Y\sm W\) by normality
\cite{A-grauert}. They agree by density. The separations persist on
closures, so \(J\) is injective. Locally it is finite onto its image
by the isolated-fibre theorem. The image germ has dimension \(d\),
hence is the whole target germ. A finite one-to-one map onto this
normal germ is an isomorphism. This proves smoothness of \(Y\) and
the assertion about \(J\).

\emph{Recovery from a triple.}
Put \(X=D/G\). Near any point of \(D\) a small invariant neighbourhood
for its finite stabilizer has disjoint translates by distinct stabilizer
cosets. These finite quotient charts give a normal space \(X\).
The nonfree values form a closed analytic set by finiteness in the
charts. They include \(\Sing X\). Over the smooth part they are exactly
the critical values, by local inversion and the identity theorem.
There the Jacobian cuts out a hypersurface if it vanishes at all,
and finite maps preserve dimension. Thus the nonfree values are
\(\Sing X\cup B\), where \(B\) consists of the divisorial components.
At a general point over such a component the stabilizer acts by roots
of unity in one normal coordinate. Indeed linearize the finite action
by averaging coordinates and use an invariant Hermitian metric. At a
general point of a fixed hyperplane only elements fixing it pointwise
remain. The transverse map is \(z\mapsto z^m\), \(m>1\), giving the
meridian condition.

The ordinary part upstairs is connected by removal of a proper analytic
set. It gives \(N\), and the finite charts give the local finiteness
condition and identify the original domain with the completion.
On \(D_0\) stabilizers are trivial by local injectivity. Invariance of
the region gives \(D_0=q^{-1}T\) in these coordinates. The map \(f\)
is invariant on the whole domain by meromorphic uniqueness. For an
invariant fraction \(a/b\) on a stabilizer chart multiply numerator
and denominator by the product of the other translates of \(b\),
indexed by nonidentity stabilizer elements. Both resulting functions
are invariant and descend holomorphically. Their ratios glue on \(X\).
For a projective target take ratios in an affine chart whose hyperplane
at infinity misses one chosen point of each of the countably many
components of \(V\). Such hyperplanes exist by Baire's theorem.
The ratios define a meromorphic map \(h\) to projective space.
On \(T\) ordinary local sections recover the holomorphic map even
at values on the hyperplane. The orbit condition gives \(T\simeq V\).

\emph{The full deck group.}
Conversely the displayed formulas give a meromorphic map, since the
quotient is locally finite on each piece. Over \(T\) it gives an
ordinary covering with transitive \(G\)-action on every fibre. For
connected \(T\) the components upstairs correspond to the orbits of
the image of \(\pi_1(T)\) acting by translations on \(G\). Surjectivity
gives a connected covering, whose deck maps are determined by one value.
If there are several components, \(G\) carries any one onto any other
over \(T\). Interchanging two and fixing a third would give a deck map
outside \(G\), since \(G\) acts freely here. A nonidentity deck
map on one component extended by the identity on the other is excluded for the same reason.
Each component’s stabilizer acts transitively
on the fibres within it, so each of the two components has degree one.
This is the second case of (3), with the full group of order two. For disconnected \(T\), acting over one
component and fixing the rest likewise forces \(G=1\), which suffices.
The density assertion follows since \(q\) is an open surjection.

Finally an isomorphism descends to the indicated \(\alpha\). Conversely
the subgroup condition lifts \(\alpha\) on ordinary covers, and
uniqueness extends the lift over the completions. It conjugates the
deck groups and preserves the maps and the marked regions as required.
\end{proof}

\lead{Equality in the given coordinates}
Two sets of data give literally the same marked triple if and only if a base isomorphism $\alpha$ as above has a lift $\beta:W\to W'$ with $J'_0\beta=J_0$. Indeed the identity of the common domain descends to $\alpha$ and gives this lift on the ordinary part. Conversely $\beta$ extends uniquely to the completions, where $J'\beta=J$ by continuity. The formulas of Theorem~\ref{denseclass} then coincide. For unmarked triples omit the condition on $T$.

\subsection{Planar coverings with prescribed ramification}\label{planarram}
The entry \emph{Uniformization} also considers planar coverings with ramification \cite{A-ency}. Let $B$ be closed and discrete in a Riemann surface $S$. We consider connected coverings off $B$ which over a small disc about each $b\in B$ are disjoint unions of discs with maps $z\mapsto z^e$, $1\le e<\infty$. The degrees may vary between discs. Call the covering regular if it is regular off $B$. Here planar means conformally equivalent to a domain on the sphere.

Put $S^*=S\sm B$, $\Lambda^*=\pi_1(S^*,o)$ and let $\mu_b$ be a positive meridian about $b$, based by any path from $o$. For $H\le\Lambda^*$ use the graph in Section~\ref{A-s:triples} on $S^*$, replacing the group of labels there by the set of cosets $H\backslash\Lambda^*$ with right multiplication.

\begin{variant}[Ramified planar coverings]\label{ramified}
The isomorphism classes over $S$ are the conjugacy classes of subgroups $H$ satisfying the following two conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The graph satisfies \eqref{A-e:planar} for every finite connected subgraph with at least one edge.
\item Every cycle of $\mu_b$ on $H\backslash\Lambda^*$ is finite. Its length is the degree at the corresponding point over $b$.
\end{enumerate}
The deck group is $N_{\Lambda^*}(H)/H$, where the numerator is the normalizer of $H$. Regular coverings correspond to normal $H$. For them a prescribed order $e_b$ is equivalent to order $e_b$ of $\mu_b$ in $\Lambda^*/H$.
\end{variant}

\begin{proof}
Classify the connected coverings of $S^*$ by the subgroup of loops closing at a chosen lift of $o$ \cite[\S1.3]{A-hatcher}. Changing the lift conjugates this subgroup. Lifting the edges gives precisely the indicated graph. The proof of Theorem~\ref{A-t:triples} uses only the lifted triangulation to detect genus, so (i) tests genus zero without normality.

Above a punctured disc the components correspond to orbits of its fundamental group on the fibre. A cycle of length $e$ gives the subgroup $e\Z\subseteq\Z$, hence the covering $z\mapsto z^e$ on a punctured disc. The covering isomorphism is holomorphic by local inversion. Filling the centre gives the required extension, unique up to isomorphism since changes of the root coordinate over the same base coordinate are rotations. An infinite cycle cannot occur in a power map. The added centres form a closed discrete subset of the resulting surface. There are only countably many by countability of the fibre and of $B$.

Filling these points does not change the genus. Indeed any two compact curves of intersection number one can be perturbed away from the closed discrete set. The planar conclusion follows from Koebe’s theorem as in Theorem~\ref{A-t:triples}. The ordinary deck transformations extend over the added points by the same root coordinates. On the fibre they are precisely the permutations commuting with right multiplication, given by left multiplication by the normalizer modulo $H$. This action is transitive precisely for normal $H$. In that case the meridian acts by translation, proving the order assertion.
\end{proof}

\lead{Actual coordinates}
Take every conformal embedding of the completed surface into the sphere and transport the map and its deck group. These embeddings can also be obtained from Theorem~\ref{paths} applied to the completed surface as base with the entire fundamental group as period subgroup. Two embeddings yield the same map in the same coordinates precisely when they differ by a deck transformation of the ramified covering. For a nonregular covering the deck group is not transitive on ordinary fibres.

\lead{Existence for prescribed orders}\phantomsection\label{ram-exists}
Give each $b\in B$ an order $m_b\ge2$ and allow no other branching. A regular branched covering with simply connected source exists except on the sphere with one mark or two marks of unequal orders \cite{scott,ulorb}. The source, when it exists, is one of the three models of Section~\ref{A-s:triples}.

Indeed the once-punctured sphere is simply connected. For two punctures the meridians are inverse generators of $\Z$ and must have equal orders in every quotient. Equal orders $e$ are realized by $z\mapsto z^e$ with marks at $0,\infty$. With no marks use ordinary uniformization.

Form the normal closure $L$ of the powers $\mu_b^{m_b}$ in $\Lambda^*$ and put $\Pi=\Lambda^*/L$. A necessary condition is that each $\mu_b$ have order exactly $m_b$ in $\Pi$. Indeed the ordinary monodromy of any regular solution factors through $\Pi$. Conversely, if the orders are exact, take the ordinary covering for $L$ and fill its punctures by the power maps in the proof of Proposition~\ref{ramified}.

The filled surface is simply connected. Every loop can be moved off the discrete set of added centres. Before filling, its class projects to a product of conjugates of powers $\mu_b^{\pm m_b}$. Lift each conjugating path, go around the corresponding centre and return by the reverse path. After filling, each such loop contracts across the new disc. This also proves planarity without a separate graph test.

Other regular solutions correspond to normal subgroups of $\Pi$ meeting each stabilizer trivially. Their ordinary subgroups contain $L$, and any nontrivial intersection reduces a ramification order.

\lead{Checking one order at a time}
Since $\mu_b^{m_b}=1$ in $\Pi$, it suffices to realize order $m_b$ in a quotient. The quotient may depend on $b$.

If $S$ is noncompact, a relation $\mu_b^k\in L$ uses finitely many conjugating paths and one compact homotopy. Enclose these, the meridian discs and their centres in a compact connected subsurface with nonempty boundary disjoint from $B$. Only finitely many marks lie inside. The fundamental group of the punctured subsurface is free on handle generators, puncture loops and all but one boundary loop. This follows by eliminating the last boundary loop from the surface relation. Sending the loop at $b$ to $1$ in $\Z/m_b\Z$ and the other free generators to zero gives $m_b\mid k$.

For a compact surface of positive genus use the presentation in which the product of the handle commutators followed by the puncture loops is one. Over $\Z/m_b\Z$ send the first handle pair to the matrices $I+E_{12}$ and $I+E_{23}$, where $E_{ij}$ is a matrix unit of size three. Their commutator is $I+E_{13}$, of order $m_b$. Send $\mu_b$ to its inverse and all other generators to the identity.

On the sphere with at least three marks retain $b$ and two others of orders $m_1,m_2$. Take a triangle with angles $\pi/m_b,\pi/m_1,\pi/m_2$ in the sphere, Euclidean plane or hyperbolic plane according as their sum is greater than, equal to or less than $\pi$ \cite{scott}. If its side reflections are $r_1,r_2,r_3$, the rotations $r_1r_2,r_2r_3,r_3r_1$ have product one and the required orders after labelling the vertices. The other meridians map to the identity.

\clearpage
\section{One orbit on every fibre}\label{whole}
If the source may be an arbitrary complex manifold, take the universal covering of $Y$. The complex charts lift, and $\widetilde Y/\pi_1(Y)\simeq Y$. The deck group acts simply transitively on each fibre and can be trivial. If $Y$ is a space of places, preserving the position tuple again forces preservation of the place. Requiring a Euclidean parameter domain changes the problem.

Let $p:D\to M$ be a surjective local biholomorphism from a connected domain. If a group of symmetries is transitive on each fibre, then $p$ is a regular covering. In fact, take a local inverse on a connected ball. Its translates exhaust the preimage by transitivity. Two such sections agreeing at one point agree throughout by local inversion. Distinct translates as sections thus have disjoint open images, as required. A deck transformation is determined by one value, so the given group is full.

In particular, for a connected complex $d$-manifold $M$ the unramified question with a variable Euclidean domain is equivalent to asking whether $\widetilde M/N$ embeds as a domain in $\C^d$ for some normal subgroup of $\pi_1(M)$ \cite{A-hatcher}. This is also the special case $X=M$, $B=\varnothing$, $T=X$, $h=\id$ of Theorem~\ref{denseclass} for an embedded target. Here there is no restriction to a smaller region.
It even suffices for the covering argument that some parameter in each fibre have full rank. Differentiating $p\gamma=p$ shows the rank to be constant along an orbit. We first give an obstruction which permits arbitrary behaviour over the singularities.

\begin{thm}\label{axis}
For \(d\geq2\) take the hypersurface
\[
       X=\{(a,x,y,z)\in\C^{d-2}\times\C^3:xy=z^2(z-1)\}.
\]
Its smooth locus \(M\) is connected. A holomorphic map from a domain in \(\C^d\) into \(X\) with a full-rank preimage over every point of \(M\) cannot have a group of biholomorphic symmetries transitive on every fibre over \(M\). There is no condition on the fibres over \(X\setminus M\).
\end{thm}
\begin{proof}
The singular locus is \(x=y=z=0\). In the following charts we suppress the coordinates \(a\), which are carried along unchanged, and put \(Z=1+tw\). The two maps
\[
  (t,w)\longmapsto(t,Z^2w,Z),\qquad
  (t,w)\longmapsto(Z^2w,t,Z)
\]
are local biholomorphisms into \(M\). For the first map recover \(w\) as \((z-1)/x\) when \(x\ne0\) and as \(y/z^2\) when \(z\ne0\). The second map interchanges \(x\) and \(y\). Their images cover \(M\) and intersect, proving connectedness.

Suppose such a map \(f\) and group exist. Apply the covering argument above to \(f^{-1}(M)\to M\). The two displayed maps have simply connected sources, so they lift to the parameter domain. Denote the lifts by \(g,h\), choosing them to agree at the point with \(a=0\) and \(t=w=0\). Both lifts depend on \(a\), which we omit from the formulas. Since \(\{Z\ne0\}\) is connected, uniqueness of lifts gives
\[
                 g(t,w)=h(Z^2w,t/Z^2)\qquad (Z\ne0).
\]
To see the obstruction, set \(x=u^2\), \(z=uv\) and \(y=v^2(uv-1)\). This parametrization is unchanged when both signs are reversed. The identity on the overlap shows that the two local lifts give a single map away from \(u=v=0\),
\[
 g\left(u^2,\frac{uv-1}{u^2}\right)\quad (u\ne0),\qquad
 h\left(v^2(uv-1),\frac1{v^2}\right)\quad (v\ne0).
\]
The inner changes of variables have Jacobian determinants \(2\) and \(-2\). The lifts are locally biholomorphic, so the resulting map has nowhere vanishing Jacobian determinant. Both formulas show that the lift itself is unchanged by \((u,v)\mapsto(-u,-v)\).

Regard the map as taking values in \(\C^d\). Hartogs extension across the codimension two set \(u=v=0\) applies to each coordinate and to the reciprocal of the Jacobian determinant. The product of the extended reciprocal and the determinant of the extended map is still 1 by continuity. Local injectivity at the origin contradicts the equality at opposite points.
\end{proof}
\lead{A smooth example}
Even smooth affine hypersurfaces need not have a Euclidean covering domain. We give the argument since it uses a different obstruction. For \(d\geq2\) put
\[
        Y_d=\left\{(u,v)\in\C^d\times\C:\sum_{j=1}^d u_j^2=v^3-v\right\}.
\]
The roots of \(v^3-v\) are simple, so \(Y_d\) is smooth. In coordinates \(a=u_1+i u_2,\ b=u_1-i u_2\) the equation becomes \(ab=v^3-v-\sum_{j\geq3}u_j^2\). Its polynomial is primitive and linear in \(b\), hence irreducible. The chart \(a\ne0\) is connected and dense.

Consider the two real submanifolds of \(Y_d\)
\[
 S_-:\ -1\leq v\leq0,\quad u\in\R^d,\qquad
 S_+:\ 0\leq v\leq1,\quad u\in i\R^d.
\]
Dividing \(u\) by \(\sqrt{1-v}\) on \(S_-\) gives a sphere since \(-v(1+v)=1/4-(v+1/2)^2\). Dividing by \(i\sqrt{1+v}\) on \(S_+\) gives the other sphere. They meet only at the origin, transversely, since \(u\) is a local coordinate there and the tangent spaces are \(\R^d\) and \(i\R^d\).

Both spheres lift through the same chosen point of any covering since \(d\geq2\). Their lifts are embedded and still meet transversely once. In a domain in \(\R^{2d}\) the difference map on the product of the two lifted spheres would have exactly one regular preimage of zero. Its degree modulo two is zero, since its compact image misses a point \cite[Chapter 2]{A-guillemin}. This contradiction proves the assertion. See Stout and Zame \cite[p.~46]{A-stoutzame} for the intersection argument and \cite[Cor.~7 and \S6]{A-early} for the two cycles in local coordinates.
\lead{The cubic with branching}\phantomsection\label{branched}
The same $Y_d$ is a quotient of a domain in $\D^d$ once branching is allowed \cite[Ch.~25, Proposition~10]{long}. With branching we can no longer lift both spheres through a prescribed point by the covering argument. We construct the quotient in two steps, first realizing a quartic as a quotient of a product of curves, then passing to $Y_d$ by independent changes of sign. The first step uses Terasoma’s construction for Fermat hypersurfaces \cite[Theorem~2.4.2]{B-tera}. See also Uludağ \cite[\S3]{B-ul} for coverings of symmetric powers.

Use coordinates $[x_1:\cdots:x_d:a:b]$ in $\PP^{d+1}$ and put $s=a-b$, $t=a+b$. The quartic
\[
       \sum_j x_j^4=st(t^2-s^2)=\frac{(a+ib)^4-(a-ib)^4}{2i}
\]
is a Fermat hypersurface after a linear change of coordinates. On $s\ne0$ take $u_j=x_j^2/s^2$ and $v=t/s$. Setting $s=1$ shows that this is the quotient onto $Y_d$ by independent signs of the $x_j$.

In Fermat coordinates $[X_1:\cdots:X_{d+2}]$ the equation is $\sum X_j^4=0$. Choose $d+2$ distinct complex numbers $c_j$. Take the curve $C$ over the line
\[
          [b_j^4]_j=[c_j A+B]_j,\qquad [A:B]\in\PP^1 .
\]
This is the inverse image of the line by coordinatewise fourth powers in projective space. Only one coordinate can vanish at a time, and then its fourth power has a simple zero on the line. This gives smoothness and ramification index four. Loops around the $d+2$ exceptional points generate all independent changes of fourth roots modulo common scaling, giving connectedness. By Riemann--Hurwitz the Euler characteristic is $4^{d+1}(2-3(d+2)/4)<0$, so $C$ is covered by the disc.

On $C^d$ with rows $[b_{ij}]_j$ take
\[
         X_j=\lambda_j\prod_{i=1}^d b_{ij},\qquad
         \lambda_j^4=1\bigg/\prod_{k\ne j}(c_j-c_k).
\]
At most $d$ columns vanish because each row has at most one zero. Thus the product defines a projective point. Scaling one row multiplies all the $X_j$ by the same factor.

\lead{Recovering the factors}
Choose the scale in each row so that $b_{ij}^4=A_i c_j+B_i$. Then
\[
 R(T)=\prod_{i=1}^d(A_iT+B_i),\qquad R(c_j)=X_j^4/\lambda_j^4.
\]
There are $d+2$ evaluation points. The coefficient of $T^{d+1}$ in their Lagrange interpolation polynomial is
\[
              \sum_j\frac{R(c_j)}{\prod_{k\ne j}(c_j-c_k)}
                     =\sum_j X_j^4 .
\]
It vanishes since $\deg R\le d$. Conversely, given a Fermat point, interpolate the values $X_j^4/\lambda_j^4$. The same identity makes the degree at most $d$. Homogenize to degree $d$ before factoring, so a degree drop merely gives factors with $A_i=0$. Unique factorization recovers the rows of fourth powers up to order and scale. In each nonzero column adjust one root by a fourth root of unity to give the prescribed $X_j$.

For two such arrays giving the same projective point, permute and rescale rows so their fourth powers agree. The products now differ by a common fourth root of unity, removed by rescaling one row. The entrywise ratios at nonzero entries are fourth roots of unity. In each column containing zeros, assign a multiplier at one zero to make the column product of multipliers one. Thus row permutations and fourth-root multipliers with column products one act transitively on each fibre. They generate a finite group. The induced bijection from its quotient onto the Fermat hypersurface is proper by compactness, hence finite. It is an isomorphism by normality of the hypersurface.

\lead{Passing to the cubic}
Adjoin sign changes in the first row in the $x_j$ columns. They lift the signs giving $Y_d$ and the enlarged group is still finite. Its lifts to the universal cover $\D^d$ form a finite extension of the deck group, hence act properly discontinuously. Delete the inverse image of $s=0$, a proper analytic subset. The connected domain that remains has quotient $Y_d$ with one orbit in each fibre. The sign changes have fixed points over $x_j=0$, so the map is branched.

\lead{Allowing every branch divisor}
For a connected normal target $X$ of dimension $d$ the test for a quotient of the whole domain is now explicit. Vary $B,N$ in part~(1) of Theorem~\ref{denseclass} and require the coordinate test of part~(2). Each choice that passes gives a quotient $Y/G\simeq X$ by the completion in the proof. Conversely the recovery argument of Theorem~\ref{denseclass} gives these data from the quotient projection. Neither the completion nor the coordinate test on $Y$ needs an embedding of $X$.

Even if we ask only for a holomorphic surjection with one orbit in each fibre, the group of biholomorphisms acts properly discontinuously by the graph argument of Theorem~\ref{pairclasses} below. The induced map from the quotient to $X$ is bijective. It is finite as a map germ by the isolated-fibre theorem, and the image germ has full dimension. Normality of $X$ makes it an isomorphism. Thus the same test applies.

\clearpage
\subsection{Which targets can be quotients?}\label{obstruction}
There are two distinct requirements at a singular value. A holomorphic map may have one orbit in each fibre without identifying the target, as a complex space, with the quotient. For instance $t\mapsto(t^2,t^3)$ is bijective onto the cusp with trivial group, but its inverse is not holomorphic at the origin.

\lead{One orbit on a reduced target}
Let $X$ be reduced and irreducible of dimension $d$ and let $\nu:\widetilde X\to X$ be its normalization. All holomorphic surjections from a domain of dimension $d$ whose fibres are the orbits of a group of biholomorphisms are obtained as follows \cite[Ch.~27, p.~478]{long}. Choose a connected open subset $O\subseteq\widetilde X$ meeting every fibre of $\nu$ exactly once. Use the preceding quotient test over $O$, and compose with $\nu$.

Indeed the induced map from the normal quotient to $X$ is bijective. It lifts to $\widetilde X$ by the universal property of normalization \cite{A-grauert}. The lift is injective, hence an open embedding by the finite map argument of Theorem~\ref{denseclass}. Its image gives $O$. Conversely the choice of $O$ ensures precisely one orbit. An isomorphism with the quotient requires $X$ to be normal.

\begin{variant}[A manifold admitting no such quotient]\label{k3}
Let $Z$ be a complex K3 surface with $\operatorname{Pic}(Z)=0$. Delete any finite set $E$, possibly empty, and put $Z'=Z\sm E$. For every nonempty connected complex manifold $V$, including a point, the manifold $Z'\times V$ is not a quotient of a domain in $\C^d$ or $\PP^d$ by a properly discontinuous group of biholomorphisms, where $d=2+\dim V$. Branching is allowed.
\end{variant}

\begin{proof}
Such surfaces exist and are simply connected \cite[Chs.~1, 7 and 16]{huy}. A nonempty effective divisor on $Z$ would give a nonzero section of a trivial line bundle with a zero, contradicting compactness. A hypersurface in $Z'$ would extend across $E$ by the Remmert--Stein theorem \cite{rs}. Thus $Z'$ has no hypersurface. It is still simply connected, since loops and their filling discs can be moved off a finite set in real dimension four.

Suppose that a quotient exists. By the local finite quotient argument in Theorem~\ref{denseclass}, the branch set on the smooth target is empty or a divisor. Choose an ordinary value and the slice $Z'\times\{v\}$ through it. The restriction of the divisor to this slice is defined and must be empty. Hence the inclusion of the entire slice lifts holomorphically through the ordinary covering to the domain.

The lift gives a nonconstant map $Z'\to\PP^d$, using the affine chart in the Euclidean case. A hyperplane through one image point and missing another pulls back to a nonempty effective divisor, a contradiction. See \cite[Ch.~27, Prop.~20]{long} for the affine case.
\end{proof}

Theorem~\ref{manifold} still parametrizes the manifolds in Proposition~\ref{k3}. They cannot themselves be manifolds of regular places in affine space, since a position map would immerse every slice in $\C^n$.

\lead{Choice of domain}
The classical curve theorem fixes three possible simply connected models. Greb, Kebekus and Taji \cite[\S1.2]{A-gkt} discuss the classification of compact varieties with prescribed models such as $\PP^d$, $\C^d$ and the ball. A different local result applies to each smooth point of a complex irreducible quasi-projective variety. Griffiths \cite[Theorem~I]{A-griffiths} gives a Zariski-open neighbourhood whose universal covering is a bounded domain. Bers connects that result with Hilbert’s question in the passage quoted in \cite[pp.~37--38]{A-bers}. The neighbourhood may depend on the point. In Theorem~\ref{AT-main} we keep one map on the whole polydisc and vary the open set on which it is a covering.

\clearpage
\subsection{One orbit at a smooth point and one at a singularity}\label{singularfibres}
Theorem~\ref{axis} leaves two questions about the hypersurface $xy=z^2(z-1)$ with $d-2$ free coordinates. Can branching remove the obstruction? If it can, must there be torsion in the group?

Both answers are affirmative. A transitive action over every smooth point has a finite nontrivial stabilizer somewhere over the smooth locus. Indeed Theorem~\ref{axis} gives a smooth value with only critical preimages. Restrict to the connected inverse image of the smooth locus and use the local finite quotient description in Theorem~\ref{denseclass}. A point with trivial stabilizer would have an inverse chart. Conversely the full hypersurface is a branched quotient of $\D^d$, including the singular fibres \cite[Ch.~24, Thms.~4--5, pp.~338--341]{long}. The two-dimensional construction uses a product of curves. For each free coordinate use the branched plane quotient in Section~\ref{ends}.

\lead{Transitivity determines the full group}
Let a group of symmetries of a holomorphic surjection between connected complex manifolds of equal dimension act transitively over each value. It is the full symmetry group. Indeed choose a point of full rank by Sard’s theorem. Any symmetry agrees in value there with a group element, hence agrees locally by local inversion and globally by the identity theorem. The same proof works when transitivity is assumed only over the smooth locus of a reduced equidimensional target.

Over a smooth value a stabilizer is nontrivial precisely at a critical parameter. Local inversion proves one direction. For the other, the action is properly discontinuous by the graph proof of Theorem~\ref{pairclasses}, which works in manifold charts. A point with trivial stabilizer has a neighbourhood disjoint from all its nonidentity translates. By transitivity the map is injective there, hence biholomorphic onto its image in the smooth locus.

\lead{Failure at a single value}
Consider the affine threefold of matrices with determinant zero,
\[
                     Q=\left\{\begin{pmatrix}a&b\\ c&e\end{pmatrix}:ae=bc\right\}.
\]
Its smooth part $Q\sm\{0\}$ is a branched quotient of $\C\times(\C^2\sm\{0\})$. The entire threefold admits no holomorphic surjection from a connected smooth threefold with all fibres single orbits of biholomorphisms \cite[Ch.~24, Prop.~7]{long}.

To see the first assertion, fix a lattice $\Lambda$ and write $\wp=f_2/f_1$, with $f_1$ entire having double zeros exactly at the lattice points. Then $F=(f_1,f_2)^{\mathsf T}$ never vanishes. The direction $[F]$ gives the quotient of $\C$ by $\gamma t=\pm t+\lambda$, $\lambda\in\Lambda$ \cite{ahlfors}. Write $F(\gamma t)=j_\gamma(t)F(t)$ with $j_\gamma$ holomorphic and nowhere zero. Use the map and substitutions
\[
     (t,u,v)\mapsto (uF(t),vF(t)),\qquad
     (t,u,v)\mapsto(\gamma t,u/j_\gamma(t),v/j_\gamma(t)).
\]
The multiplier identity gives the group law. Proper discontinuity follows on the first coordinate. A nonzero matrix in $Q$ determines the common column direction and hence the orbit of $t$. The scalars are then unique.

For the converse an orbit over zero would be discrete by proper discontinuity, which follows as in Theorem~\ref{pairclasses}. At a point over zero work in the factorial ring of holomorphic germs in three variables. Write $a=g\alpha$, $c=g\beta$ with $\alpha,\beta$ relatively prime. Neither entry is identically zero by surjectivity. The equation gives $b=h\alpha$, $e=h\beta$. At the point either $\alpha=\beta=0$ or $g=h=0$. Each pair of equations, when it vanishes there, cuts out a germ of dimension at least one in the zero fibre. This contradicts discreteness.

In particular, covering the ordinary positions of an equation and including every singular value are different demands even if critical points are permitted over the ordinary positions.

\clearpage
\subsection{Which singular values must be omitted?}\label{fill}
Fix a connected normal complex space $N$ of dimension $d>0$. Put $R=N_{\reg}$ and write $Q\subseteq N$ for the points with a neighbourhood isomorphic to a finite linear quotient of a ball. Include smooth points in $Q$. We require a holomorphic map of a domain in $\C^d$ into $N$, with one symmetry orbit in each nonempty fibre and at least one full-rank parameter over every point of $R$.

\lead{The complete list of images}
First choose a connected regular covering $p:U\to R$ by a domain in $\C^d$. If there is no such covering there is no solution. For any one such covering the possible images are exactly
\[
                        R\subseteq O\subseteq Q,\qquad O\text{ open in }N .
\]
The covering over $R$ up to isomorphism and the choice of $O$ classify the maps up to equivariant biholomorphism over $N$. The same statement holds if boundedness is required throughout \cite[Ch.~11, Thms.~6.1 and 6.6]{long}. See also \cite{A-orbit,oldbounded}.

Indeed every parameter above $R$ is regular by transitivity. The inverse image of $R$ is connected, since only a proper analytic set has been removed. The covering argument of Section~\ref{whole} applies there. Proper discontinuity follows on the whole domain by the graph argument of Theorem~\ref{pairclasses}. Passing to the quotient gives an injective map to the normal space $N$, hence an open embedding. The finite stabilizer charts put the entire image in $Q$.

The converse uses the filling theorem cited above. For this Euclidean covering of $R$ the points of finite local monodromy are precisely $Q$. The covering extends in its given coordinates to a domain $U^+\supseteq U$ with quotient $Q$. Locally above each quotient point the extension is a union of finite quotient charts. Take the inverse image of $O$. It contains the connected dense set $U$ and is therefore connected. Uniqueness of filling gives the classification. When the source itself must be the full ball or polydisc the image must be $Q$ \cite[Ch.~11, Cor.~7.3]{long}.

\lead{Approach to an omitted value}
Given such a covering of $R$, the points of $N\sm Q$ must be omitted. If the Euclidean domain may vary, each point of $Q\sm R$ can be included or omitted. Every omitted point is accessible along a path. Take an analytic arc through it in $R$ off the centre, for instance by projection of a generic disc in a resolution. Lift a radial segment of the punctured arc by $p$. The lift leaves every compact subset by continuity. For a full ball or polydisc \cite[Ch.~11, Thm.~7.2]{long} gives more. For an incoming arc $c$ each logarithmic lift of $c(e^{2\pi i\zeta})$ converges to a single Euclidean boundary point as $\operatorname{Im}\zeta\to\infty$, even with arbitrary winding. On sectors with a fixed branch of the logarithm the convergence is nontangential.

\lead{Finitely many orbits}
A different problem requires a surjection of the full polydisc onto $N$, locally biholomorphic over $R$, with finitely many orbits in every fibre. For a fixed torsion-free Fuchsian group $H$ of the first kind constructed in \cite[Ch.~7, Thms.~1--2]{long} (see also \cite[Thm.~10.3 and Cor.~10.5]{A-valence}), such a map with full symmetry group $H^d$ exists exactly when $Q=N$. Here the limit set of $H$ is the entire unit circle. The finite-orbit condition includes all singular fibres, unlike the bound in Theorem~\ref{systems}.

\lead{A forced boundary value}
For every $d\ge2$ there is a bounded neighbourhood of the vertex in a normal affine cone whose punctured regular locus has the ball as universal cover. No holomorphic map of a smooth $d$-fold into this neighbourhood has an isolated preimage of the vertex \cite[Ch.~22, Prop.~7.7]{long}. The vertex is therefore omitted in the one-orbit problem, since a properly discontinuous orbit is discrete. Nevertheless each incoming holomorphic arc from the smooth locus lifts on sufficiently short sectors of opening less than $2\pi$ nontangentially to the same point of the boundary sphere. Conversely the covering map tends to the vertex on every nontangential approach to this point. The unrestricted parametrization of Corollary~\ref{AT-equations} reaches the vertex, necessarily with a positive-dimensional fibre germ at each preimage.

\clearpage
\subsection{Restrictions on the source and on the branch orders}\label{fixedmodels}

\lead{Bounded domains}
For an unramified regular covering of a connected manifold $M$, take $N\lhd\pi_1(M)$ and form $Y=\widetilde M/N$. To require a bounded domain as source, retain $N$ precisely if $Y$ admits $d$ bounded holomorphic functions separating points jointly. Their tuple is an open embedding by injectivity and equality of dimensions. Conversely the coordinates of a bounded realization give the functions. Equivalently, on each member of a connected exhaustion of $Y$ by relatively compact domains require a holomorphic embedding into $\D^d$ whose Jacobian determinant at a common base point, in fixed local coordinates, has modulus bounded below by the same positive constant.

Indeed diagonal normal convergence on compact sets gives a limit, with nonzero determinant at the base point. Hurwitz applied to the determinants gives local invertibility everywhere. If two disjoint inverse charts had a common value, both approximating images would contain that value for all large indices, by stability of a simple zero. Thus the limit is injective. For finite polynomial tests see \cite{oldbounded} and \cite[Ch.~22, \S2]{long}. The case $N=1$ tests the universal cover alone.

\lead{An invariant component on the sphere}\label{ordinary}
For a triple of Section~\ref{A-s:triples} whose group acts by Möbius transformations, let $\Omega(G)$ be the open set of discontinuity on the sphere. The extensions are unique and form a discrete group by proper discontinuity on $D$. To require $D$ to be an invariant component of $\Omega(G)$, as in \cite{A-ency}, impose
\[
                         \partial D\cap\Omega(G)=\varnothing .
\]
Indeed $D$ is then open and closed in its component. For compact $S$ this is automatic. The component containing $D$ is invariant and its connected Hausdorff quotient contains the compact open subset $D/G\simeq S$, which must exhaust it. For the trivial group acting on the disc the test fails, since $\Omega(G)$ is the sphere.

\lead{Why the individual orders are insufficient}
At a crossing of the coordinate axes one can send both meridians to the same involution. This gives order two on each branch but completes to the singular double cover $t^2=xy$. Sending the meridians to independent involutions gives the smooth cover $(u,v)\mapsto(u^2,v^2)$. The first cover is obtained from the second by identifying $(u,v)$ with $(-u,-v)$ and taking $t=uv$. Thus the individual orders agree while the local groups at the crossing have orders two and four. Section~\ref{divisor} gives the full test.

\lead{Restrictions on the covering domain}
Every full regular continuation in affine space admits an orbit projection from a connected Stein manifold of its dimension, with finite stabilizers \cite[Ch.~25, Thm.~23]{long}. This need not provide global coordinates in $\C^d$.

Conversely, for each $d\ge2$ there is a full regular continuation with a bounded simply connected covering domain for which none of the following sources gives a one-orbit presentation, even allowing branching \cite[Ch.~28, Thm.~15]{long}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A bounded homogeneous domain, in particular the ball or polydisc.
\item A bounded convex domain with Gromov hyperbolic Kobayashi metric.
\item A bounded domain with smooth strongly pseudoconvex boundary.
\end{enumerate}
The same exclusions hold if orbit separation is required only on a dense open part of the source of the invariant surjection.

\clearpage
\subsection{Prescribed orders in higher dimension}\label{divisor}
On a Riemann surface the local group at a mark is cyclic, and filling a puncture gives a smooth disc. For a divisor in several variables distinct components can meet. One must check both finiteness of the local groups and smoothness after completion.

Keep the normal base $X$, reduced divisor $B$ and group $P=\pi_1(X^\circ)$ of Theorem~\ref{denseclass}. We seek a quotient of a connected smooth manifold onto $X$, with branch divisor exactly $B$ and general ramification order $m_i\ge2$ along each component $B_i$. Let $\mu_i$ be a meridian at a general smooth point of $B_i$. Put
\[
           L=\langle\!\langle\mu_i^{m_i}\rangle\!\rangle_P,\qquad \Pi=P/L.
\]
Use the following three tests \cite[Ch.~27, Thm.~5]{long}. For the general theory of branched coverings see \cite{namba,ulorb}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The image of each $\mu_i$ has order exactly $m_i$ in $\Pi$.
\item At each point of $X$ the local fundamental group of the ordinary part has finite image in $\Pi$ on some connected neighbourhood.
\item The normal completion $T$ of the ordinary covering belonging to $L$ is smooth.
\end{enumerate}
If any test fails there is no such presentation. When all three pass, $T$ is simply connected. All presentations up to isomorphism over $X$ are
\[
           T/K\longrightarrow X,\qquad K\lhd\Pi,\qquad
           K\cap\Pi_t=1\quad(t\in T),
\]
where $\Pi_t$ denotes the stabilizer. Apply the coordinate test of Theorem~\ref{denseclass} to the inverse image of $K$ in $P$ to select Euclidean or projective domains.

\lead{Why the local tests are necessary}
Given a presentation, let $N$ be its ordinary covering subgroup. At a general point of $B_i$ the transverse map is a power map, so $L\subseteq N$ and $\mu_i$ has exact order $m_i$ even modulo $N$. This proves (i).

To prove (ii) and (iii) we compare the two ordinary coverings locally. A priori the covering for $L$ may have more sheets than the one for $N$. We show that over a small chart their connected pieces are isomorphic.

Choose a small quotient chart $D\to V$ with $D$ a ball and put $V^\circ=V\cap X^\circ$, $D^\circ$ its inverse image. The kernel of local monodromy in $P/N$ is the image of $\pi_1(D^\circ)$ in $\pi_1(V^\circ)$. Each loop in $D^\circ$ bounds a disc in $D$. Perturb the disc relative to its boundary to miss the strata of complex codimension at least two and to meet the smooth divisorial strata transversely. Cutting out small discs at the intersections writes the loop as a product of conjugate meridians. Downstairs each projects to a conjugate of $\mu_i^{\pm m_i}$, hence lies in $L$.

Thus every local loop killed in $P/N$ is killed in $P/L$. The reverse kernel inclusion follows from $L\subseteq N$. Thus the local covers for $L$ have the same finite model $D^\circ\to V^\circ$. Uniqueness of normal completion restores $D$ on each piece, proving (ii) and (iii).

\lead{Sufficiency}
Under (i)--(iii) the construction of Theorem~\ref{denseclass} gives $T/\Pi=X$ before coordinates are chosen. As on page~\pageref{ram-exists}, loops can be moved to the ordinary part and the lifted conjugates contract across the transverse discs. Thus $T$ is simply connected. For any presentation the identical local models just proved give a covering from $T$, with group $N/L$. Conversely, if $K\lhd\Pi$ acts freely, the projection $T\to T/K$ is locally biholomorphic. Thus $T/K\to X$ has the same local models and ramification orders as $T\to X$.

\clearpage
\section{Attainment and covering for the same map}\label{AT-start}
Can one map attain every value and, on a connected invariant open set, give a regular covering of almost all the target? As in \eqref{puncture}, $P$ denotes the cyclic covering with group $\G$. We call an open set conull if its complement has measure zero in every smooth chart.

\begin{thm}[One map and a choice of connected covering regions]\label{AT-main}
For every connected complex $d$-manifold $M$, $d\ge2$, there is a surjective local biholomorphism $F:\D^d\to M$ such that
\[
 \Aut(F)=\G,\qquad 1\le \#(F^{-1}(y)/\G)\le 2d+1\quad (y\in M).
\]
Here $\Aut(F)$ denotes the biholomorphisms preserving $F$. There is a countable family of connected invariant open sets $D_j\subset\D^d$ with the following properties.
\begin{enumerate}
\item $F:D_j\to V_j=F(D_j)$ is a regular covering of a connected conull open set, with full deck group $\G|_{D_j}$.
\item Every finite list of parameters with pairwise distinct images lies in some common $D_j$. In particular the $D_j$ cover the whole polydisc.
\end{enumerate}
There is a nonempty open set of values with several orbits for the unrestricted $F$.
\end{thm}

\noindent No $D_j$ equals $F^{-1}(V_j)$. Indeed $V_j$ meets the open set of values with several orbits, whereas each fibre in $D_j$ is a single orbit. Nor can $D_j$ be dense in $\D^d$. Take two preimages in distinct orbits. Proper discontinuity gives inverse charts about these points over the same ball, with every $\G$-translate of the first chart disjoint from the second. If $D_j$ were dense, the images of its intersections with the charts would be dense open subsets of the ball. A point common to both images would have two orbits in $D_j$.

\lead{Selecting one orbit}
Lemma~\ref{AT-selection} selects a single inverse branch of a local biholomorphism $q$ on a connected conull open set. Lemma~\ref{AT-before} constructs $q$ before puncturing. We choose the branch through the prescribed lifts and a point on the slice to be deleted. After deletion each remaining point of the section lifts to one orbit under $P$. A small circle about the missing slice makes the full lift connected.

\subsection{Selecting one inverse on a conull open set}\label{AT-select}
We join the prescribed lifts by a graph. We need local finiteness in the target. A graph escaping to infinity in the source may still accumulate over a compact subset of the target.

\begin{lem}[Selection along a graph]\label{AT-selection}
Let $q:N\to M$ be a surjective local biholomorphism, with $M$ connected of real dimension $m\ge3$. Take a locally finite smooth triangulation $\TT$ of $M$ and, for each closed top simplex $\tau$, a section $s_\tau$ near $\tau$. Mark $b_\tau\in\inter\tau$. Suppose a connected locally finite graph $L$ maps continuously into $N$, visiting the lifts $s_\tau(b_\tau)$, with composite into $M$ proper. Then there is a section $s:V\to N$ on a connected conull open set, taking the indicated values at all $b_\tau$.

One may include any further finitely many visits of the graph with distinct projections different from the $b_\tau$. The complement of $V$ lies in a locally finite union of piecewise linear sets of dimension at most $m-1$ in the given smooth triangulation.
\end{lem}
\begin{proof}
Subdivide at the visits and keep those vertices fixed. Perturb the projected graph to a proper piecewise linear embedding $J\subset M$ with a lift through the prescribed points. We give details because the lift need not come from a covering. Subdivide each edge into finitely many intervals with the original lift in inverse charts. Adjacent inverse branches agree around the common vertex, by local injectivity. Require the projected subarcs to stay in those charts and each junction in these smaller agreement sets. These are open conditions with a positive tolerance on each compact portion. The perturbed graph lifts by the very same inverses.

Use piecewise linear approximation and general position relative to the marked vertices \cite{AT-pl}. More explicitly, choose small piecewise linear coordinate balls and polygonal paths in them, using short disjoint radial germs at each vertex. Perturb the remaining arcs relative to the germs, subdividing at chart changes. Two nonincident segments have dimension sum $2<m$, so the interiors can avoid each other, all other vertices and their own nonadjacent segments. One can first fix locally finite vertex balls with distinct centres, then work edge by edge, avoiding the other vertices, fixed germs and completed edges. At their own ends use the prescribed germs. All arcs can be kept within distance one of their original images for a complete Riemannian metric. Properness and compactness of closed bounded sets give local finiteness of the entire construction. General position is therefore needed against only finitely many earlier pieces on each compact arc.

The lift extends to a section $s_J$ on a neighbourhood $O$ of $J$. Cover a neighbourhood of $J$ by a locally finite family of inverse charts agreeing with the lift along $J$. Shrink the cover so that each closure lies in the original chart. On the intersection of any two closures, the set where the inverses disagree is closed, since agreement is open. By local finiteness the union of these closed sets is closed and misses $J$. Remove it from the union of the smaller open sets. The inverses now agree on all overlaps.

Refine $\TT$ so $J$ is a subcomplex and every closed simplex meeting $J$ lies in $O$. This uses common subdivision for locally finite polyhedra and subdivision with locally prescribed mesh. Take one barycentric subdivision so that $J$ is full, meaning any simplex with all vertices on $J$ lies in $J$. Let $h$ be affine on each new simplex, equal to one on the vertices of $J$ and zero on the others. Then $h^{-1}(1)=J$. Use $s_J$ on $A=\{h>1/2\}$, which retracts onto $J$ by normalizing the barycentric weights on $J$. Use $s_\tau$ on
\[
                     C_\tau=\inter\tau\cap\{h<1/2\}.
\]
Each $C_\tau$ is nonempty and path connected. Indeed $\inter\tau\sm J$ is path connected by general position. In the refined simplex containing a point with $h<1$, reduce $h$ to $\min(h,1/3)$ by rescaling the two sets of barycentric weights proportionally, retaining their relative weights within each set. At $h=0$ use the identity. The formulas agree on faces and preserve the original open simplex. This takes any path avoiding $J$ into $C_\tau$, and the ends of a path starting and ending there can be joined to their new positions within $C_\tau$.

At $b_\tau$ choose an incident refined top simplex in $\tau$ and a vertex off $J$ in it. The segment from $b_\tau$ to this vertex crosses $h=1/2$ in $\inter\tau$. The two sections agree along the segment through that crossing, since they agree at the start and the segment up to the crossing stays in $O$. Agreement is open and closed on their common domain. Include a small open ball about the crossing in $\inter\tau\cap O$ on which they agree. This joins $C_\tau$ to $A$. Do this once per top simplex. The resulting section is holomorphic by local inversion. Only the original skeleton of dimension $m-1$ and the level $h=1/2$ can have been missed. They are null in smooth coordinates.
\end{proof}

\subsection{A locally finite construction of the map}\label{AT-realize}
We adapt the chart construction of \cite{A-attainment} and \cite[Ch.~8, \S\S3--7]{long}. In place of a single chain we use a locally finite tree. Its edges can be routed so that their projected images are locally finite \emph{in $M$}, even when $M$ has several ends. The plane domain before puncturing will be simply connected. The approximation has to preserve both coverage of the boxes and the number of inverse images over the connecting arcs.

\newpage
\begin{lem}[The map before puncturing]\label{AT-before}
For $d\ge2$ there is a simply connected proper plane domain $W$ and a local biholomorphism
\[
                    q:W\times\D^{d-1}\longrightarrow M
\]
of valence between $1$ and $2d+1$. Some open set of values has valence one. There is a disc $I\Subset W$ such that the map remains onto after deleting $I\times\D^{d-1}$. One can arrange the hypotheses of Lemma~\ref{AT-selection} for $q$, including any prescribed finite list of lifts over distinct points.
\end{lem}

\subsubsection{Boxes and the routes between them}
Put $m=2d$ and fix a complete Riemannian metric. We use one inverse chart per box and a thin connecting piece per tree edge. To bound the valence by $m+1$, keep these pieces disjoint in the target and away from points covered by boxes of all $m+1$ colours. Elsewhere they contribute at most one extra preimage. We need relatively compact boxes in holomorphic charts, each a product of open rectangles. Choose a locally finite cover $B_i$ in $m+1$ colours with disjoint closures within a colour, each box having a point outside all the other closures. Make the diameters smaller than a fixed constant that prevents two closures from covering $M$.

Start with a countable cover by boxes with closures in charts. At each colour arrange their faces transverse to a countable family of smooth patches of dimension at most $k$ containing all points still missed, initially $M$ itself with $k=m$. Small enlargements allow the face levels to avoid critical values by Sard's theorem. In the open part of each box outside the preceding closed boxes of that step, take maximal dyadic cubes with closure inside that open part. Use a translated grid in each chart so its countably many levels have the same transversality. The cube interiors are disjoint and the missed points lie on the box or grid faces. On the given patches these lie in countably many smooth patches of dimension at most $k-1$, empty if $k=0$. Repeating gives the cover. After $m+1$ colours no point remains.

Take finite subcovers on successive compact unit distance shells. The diameter bound ensures local finiteness. Shrink the retained boxes strictly while preserving coverage. For example, enclose in each box the compact set where its subordinate partition function attains the largest value among all functions. Discard redundancies successively, which preserves coverage by local finiteness, and shrink strictly once more. This gives the exclusive points. Finally choose compact cores $K_i\subset B_i$ whose interiors cover, by the same shrinking procedure.

Call the first colour red and let $T$ be the intersection of the $m+1$ unions of closed boxes of individual colours. The exterior of the closed red boxes is connected, since a path can be detoured around each of the finitely many red boxes encountered in disjoint, slightly enlarged collars. Denote by $O$ the component of $M\sm T$ containing this exterior. Every nonred box has a smooth boundary patch outside the closed red boxes. Indeed if its connected frontier were contained in their union, it would be contained in just one closed red box. A path from an exclusive point to a point outside both closures, avoiding that red box by a collar detour, contradicts this. For a red box use the same argument with another colour. The chosen patch then misses that colour and can be approached from the red exterior. Thus each patch lies in $O$ and joins the red exterior locally. If a colour is empty the corresponding avoidance condition is automatic.

Take a spanning tree of the intersection graph of the boxes. This graph is connected and locally finite. At each box use a different marker on its chosen patch for each incident edge. For each tree edge the two markers can be joined in $O$ by a path, with the paths locally finite in $M$. Indeed first move the markers to the red exterior near their boxes. Join these endpoints inside small enlargements of the two intersecting boxes, then detour around closed red boxes. Choose the enlargements and red collars with uniformly bounded diameters. The resulting path stays within a fixed metric distance of the incident boxes. Only finitely many paths can meet a compact set.

Choose one exclusive point $y_*$ to be avoided by all connecting paths. Perturb the paths off it. Small changes of endpoints within the designated patches are harmless. Below, the actual endpoints will be slightly inside the boxes, with short prescribed germs in $O$. The paths can still be taken embedded, regular and mutually disjoint with those germs. Use smooth general position in real dimension $m\ge4$, avoiding all unused endpoints and earlier arcs, with perturbations small enough to preserve local finiteness. The compact arcs then admit disjoint relatively compact open neighbourhoods $V_e\subset O$ locally finite in $M$, with closures missing $y_*$.

\subsubsection{Planar pieces and holomorphic approximation}
Represent the tree by closed round discs $S_i$ with disjoint smooth joining arcs in a horizontal strip. The arcs meet discs transversely at distinct markers and have straight portions in their interiors. The arrangement can be locally finite in the whole plane. Root the tree, put successive finite generations in successive vertical bands, and give the children of each vertex disjoint ordered subintervals of its vertical interval. The incoming arc and the fan of outgoing arcs can then be drawn without crossings. Choose disc radii small at each level. Inside disjoint annuli at the vertices the endpoints may be moved in any prescribed cyclic order, with short radial segments at the ends. Smooth the remaining corners, keeping a straight portion on each edge. Denote this planar union by $\mathcal L$ and put $P_0=\overline\D^{\,d-1}$.

Map a neighbourhood of $S_i\times P_0$ biholomorphically into $B_i$ by $f_i$ so that the interior image contains $K_i$. Use the face coordinate first, Riemann maps onto the rectangles, and a slight contraction of their arguments. The Riemann maps extend homeomorphically to the rectangle boundaries. In the last $d-1$ factors send zero to the transverse coordinates of a fixed point in the face patch. Pick as many first-coordinate boundary points as needed in the resulting arc, in the chosen cyclic order, before contraction. Their contracted images remain in $O$. This specifies the planar markers.

Use $f_i$ also on short outer intervals attached to $S_i$, ending at tips. Take the intervals short enough that the image stays inside the box $B_i$ on the full product with $P_0$, and inside $O$ on the centre line. Tip images can be chosen distinct, as each centre curve is regular and the family locally finite. The connecting arc between two tips is denoted by $J_e$. Write $A_i$ for a disc with all its short outer intervals. Choose the disjoint target paths $c_e:J_e\to V_e$ of the preceding construction with these tips and with the centre germs of $f_i$ at their ends. The germ collars can be shortened to be disjoint before the remaining paths are drawn.

Along each $J_e$ with plane coordinate $s$ choose a smooth family $\Psi_e(s,v)$, holomorphic for $v$ near $0\in\C^{d-1}$, with $\Psi_e(s,0)=c_e(s)$ and the prescribed $f_i$ on end collars. Require the columns
\[
             \partial_s\Psi_e,\quad\partial_{v_1}\Psi_e,\ldots,
                         \partial_{v_{d-1}}\Psi_e
\]
to be complex independent at $v=0$. On an arc $s=s(t)$ the first derivative means $(\dd/\dd t)/s'(t)$. Complete this nonzero first column continuously and smoothly using the path connectedness of $\mathrm{GL}_{d-1}(\C)$ on the quotient by its span. Choose lifts matching the end frames. Use these transverse linear terms in target charts, interpolating successive formulas in a common chart by a smooth cutoff in $t$. They have the same value and transverse first jet at zero, so the interpolation preserves the required jets.

On $J_e\times P_0$ use $\Psi_e(s,\lambda_e v)$ for $\lambda_e>0$ small. The entire image stays in $V_e$, and the map is injective there with independent columns. Indeed collisions for shrinking radii would limit to the same point of the embedded centre arc, where real rank $2d-1$ of the unscaled map gives local injectivity. On each $A_i$ use $f_i(s,\beta_i(s)v)$ with $\beta_i=1$ on and near the disc, smoothly decreasing to the incident $\lambda_e$ and constant near each tip. This is injective, with independent columns by the triangular derivative. The formulas match on collars. Write $f_*$ for these data.

\clearpage
\subsubsection{Holomorphic approximation on a finite tree}
Consider a finite subtree of discs and arcs, possibly ending partway along outgoing edges. Also allow a connected previously treated part to be thickened to a compact planar region with piecewise smooth boundary, having no holes, with finitely many outgoing straight intervals attached transversely. Denote this compact set by $B$. It has connected complement and finite intrinsic diameter, since the finite tree has no cycles and each thickening may be chosen by discs and narrow strips with collars. Assume the data are holomorphic near the thick parts times $P_0$, and smooth on the other arcs, holomorphic in slightly enlarged transverse variables with matching end formulas. We claim they admit arbitrarily close approximation in values and first columns by holomorphic maps near $B\times P_0$.

Plane neighbourhoods of $B$ times slightly larger polydiscs give a Stein neighbourhood basis for the compact product. Local uniform approximation near a free arc follows in a chart by Taylor expansion on a small transverse polydisc in that chart and polynomial approximation of the continuous coefficients on a short simple arc. At the attachments we have holomorphic formulas. Poletsky’s theorem \cite[Thm.~3.1]{AT-pol} gives a Stein neighbourhood of the graph. Embed this neighbourhood properly in a complex Euclidean space by the theorem of Bishop, Narasimhan and Remmert. Approximate the graph in each coordinate, apply the holomorphic neighbourhood retraction of Docquier and Grauert, invert the embedding and project to $M$, as in the proof of \cite[Lemma~2.1]{AT-for}. These final holomorphic operations preserve arbitrary first-order closeness on the compact set.

For a scalar graph coordinate $a(s,v)$ a common transverse enlargement exists by compactness, with agreement by holomorphic uniqueness. On $B$ times an intermediate enlargement approximate $\partial_s a$ by polynomials in $(s,v)$, truncating first in $v$ and applying Mergelyan’s theorem \cite{merg} to its coefficients, continuous on $B$ and holomorphic on its interior. Integrate the approximants in $s$ and approximate the integration constant $a(s_0,v)$ by a Taylor polynomial. The fundamental theorem along the arcs and the finite path length bound give uniform value control. Cauchy's estimates give transverse first derivatives on $P_0$. This proves the claim without any global approximation hypothesis on $M$.

\subsubsection{Passing to the locally finite tree}
On each edge reserve a short straight interval strictly between its tips, with the entire transverse image in a single chart, decreasing $\lambda_e$ if needed. Cut by generations. At a finite stage approximate through the far ends of all current reserved intervals, using the finite claim. Thicken the processed tree through the near ends to a compact head inside the approximation neighbourhood, with ends perpendicular to the straight intervals. The head can contain the previous head in its interior. On the next step retain the preceding approximation as data on this head. On each outgoing interval blend it back to $f_*$ in the chosen chart by a smooth cutoff constant near the ends. Use a slightly enlarged transverse polydisc on which the blend stays in the chart, choosing the two maps sufficiently close. Then follow $f_*$ through the next generation of reserved intervals. This is again a finite compactum of the permitted kind. There are finitely many outgoing intervals at each stage. Leaves need no blend.

On each original compact piece prescribe positive $C^1$ tolerances in finitely many coordinate charts. Keep the first error below a quarter of the tolerance. On reserved intervals reduce it further so that the error after blending is still below a quarter of the tolerance. This is possible since multiplication by the fixed cutoff is bounded in $C^1$ and chart changes are smooth on compact subsets. Allow another quarter for approximating the blend. For a retained piece at step $j$ require changes smaller than $2^{-j-3}$ times its tolerance. At creation of each head also fix finitely many tests covering its product with $P_0$, with positive distance from the chart boundaries. Bound subsequent changes in values and first columns by $2^{-j-3}$ times the minimum of one and these margins. Each step has finitely many demands. Thus on the union of head interiors times $P_0$ there is a limit $G$, holomorphic for $v\in\D^{d-1}$, with continuous first columns up to $P_0$ and all the required errors. In a finite tree one finite approximation suffices.

\subsubsection{Retaining coverage and obtaining the proper graph}
Injectivity and independence on each compact piece persist for small first-order errors. For injectivity, a sequence of collisions under errors tending to zero would have both parameters tending to the same point. Nearby points on the piece can be joined in it by paths of length at most a fixed multiple of their distance and staying nearby. This follows on a smooth arc, on a disc and at the transverse outward attachment, and persists on taking the product with $P_0$. Integrate the columns along such paths after subtracting their common limiting invertible linear map, first in the open transverse polydisc and then on $P_0$ by continuity. The error is smaller than the least singular value of that map times the endpoint distance, a contradiction. Image containment is stable by compactness. The same compactness argument, now using small convex neighbourhoods at potential limits, gives these properties on sufficiently thin open planar thickenings of each piece times $P_0$.

Each compact core stays covered by the interior of its disc product. In inverse coordinates the perturbed map is uniformly close to the identity on a compact neighbourhood of the inverse core. On a small closed ball about a desired value $b$, the map $x\mapsto x+b-h(x)$ for the perturbed coordinate map $h$ takes that ball into itself. Brouwer's theorem supplies a preimage. Use the tolerances above for all pieces.

Make the thickenings in the strip with only the intended incidence, one contractible overlap at each tip. Their planar union $W$ is simply connected by van Kampen on finite subtrees and local finiteness. It lies in the neighbourhood of $\mathcal L$ constructed above. Set $q=G|_{W\times\D^{d-1}}$.

Only $m+1$ vertex boxes can occur over a value. In $O$ at most $m$ occur, and the edge neighbourhoods $V_e$ supply at most one more preimage there. Elsewhere there are no edge contributions. The exclusive point $y_*$ and a neighbourhood have only one preimage, by local finiteness of both families of closures. A small planar disc $I$ in the middle of any edge thickening avoids all vertex discs. Deleting its product leaves the cores covered.

Triangulate $M$ smoothly and sufficiently finely that each closed top simplex lies in the interior of one assigned core. Use the corresponding inverse section and choose $b_\tau$ in its interior avoiding any finitely many requested values. In each vertex product join the finitely many assigned lifts to its centre by paths. The number is finite by compactness of the core. Join the centres according to the planar tree along its arcs and paths within the discs at transverse coordinate zero. This gives the graph $L$ of Lemma~\ref{AT-selection}, with vertices at the assigned lifts and the disc centres. Its projection to $M$ is proper since the compact paths belong to the locally finite families of boxes and edge neighbourhoods, finitely many per piece. In particular a compact set of $M$ meets the projected images of only finitely many compact edges. Its preimage is closed in their finite union. Add any finitely many other visits by compact paths in the source. This proves Lemma~\ref{AT-before}. \hfill$\square$

\subsection{Completing the argument and recovering the triples}
\begin{proof}[Proof of Theorem~\ref{AT-main}]
Choose $a\in I$ and identify $W$ conformally with $\D$, carrying $a$ to $0$. In these coordinates write $N=\D^*\times\D^{d-1}$, $q_*=q|_N$ and $F=q_*P$. Lemma~\ref{AT-before} gives surjectivity and the bound, since each preimage under $q_*$ accounts for one orbit. Over $y_*$ there is just one, so any symmetry agrees at a point of that fibre with an element of $\G$. Local inversion gives agreement on a neighbourhood, hence throughout. Every small open part of the punctured edge product maps into a region already covered by vertex products. Its image is therefore an open set of values with at least two orbits.

Given the finite list, prescribe its images under $P$ as lifts for $q$. Also prescribe a point $(0,v_*)$ with new $q$-value. The positive transverse dimension and local injectivity allow this choice. Apply Lemmas~\ref{AT-before} and \ref{AT-selection} to the \emph{unpunctured} product. On the resulting connected conull open set $V$, the selected section $s$ is a biholomorphism onto its open image. Set
\[
 V'=V\sm\{y:s_1(y)=0\},\qquad S=s(V')\subset N,\qquad D'=P^{-1}(S).
\]
The deleted set is a smooth complex hypersurface in $V$, so $V'$ is still connected and conull. Since $s(V)$ contains a neighbourhood of $(0,v_*)$, $S$ contains a small circle going once around the missing slice. Thus $\pi_1(S)\to\pi_1(N)=\Z$ is onto, and $D'$ is connected. The restriction of $P$ is a covering with $\G$ transitive on its fibres. The map $q_*|_S$ is biholomorphic onto $V'$. Hence $F|_{D'}$ is the desired regular covering. A deck transformation is determined by one value, giving the full restricted group.

For each $k\ge1$ the space of $k$-tuples with distinct images is an open subspace of $(\D^d)^k$. The open sets $(D')^k$ intersected with this space cover it. Take a countable subcover by second countability and then the union over $k$.
\end{proof}

\lead{Places and positions}
For a full connected regular continuation with position map $\pi:M\to\C^n$, apply the theorem to $M$. The local image of $\pi F$ at $u$ is exactly the germ $F(u)$. Every symmetry of the coordinate tuple preserves these germs and therefore preserves $F$. All regular places are reached in the interior. An affine position is attained only as a limit precisely when it belongs to $\overline{\pi(M)}\sm\pi(M)$, and any sequence tending to such a value leaves every compact parameter set. Covering assertions here are on places. Distinct branches at one position need not be identified by the group.

\begin{cor}[Analytic equations and limits]\label{AT-equations}
Let $X$ be a reduced irreducible complex analytic space of dimension $d\ge2$ and let $M=X_{\reg}$. There is one holomorphic surjection $H:\D^d\to X$ locally biholomorphic over $M$ with full group $\G$ and at most $2d+1$ orbits over each regular value. The connected covering regions of Theorem~\ref{AT-main} can be chosen over conull open subsets of $M$ dense in $X$, with the finite-list property for representatives over distinct regular values. Every holomorphic disc germ in $X$ whose punctured germ lies in $M$ lifts through its centre. Upon restriction to $H^{-1}(M)$ the omitted values in $X$ are exactly the singular values, each accessible by such a lift tending to a definite boundary point of $H^{-1}(M)$ inside $\D^d$.
\end{cor}
\begin{proof}
For related lifting statements see \cite[Thm.~1]{lift26} and \cite[Thm.~2.1]{A-attainment}. Take a connected resolution $\rho:Y\to X$ isomorphic over $M$ \cite{AT-bm}, and use $H=\rho F$ with the theorem on $Y$. Equality of images under $H$ over $M$ detects equality under $F$, so symmetry on the whole polydisc follows by the identity theorem. Remove the inverse image of the exceptional set in each covering region and its image downstairs. The removed sets are proper analytic subsets. Their complements are connected, and covering and orbit transitivity persist. Conullness transports by the biholomorphism over $M$. The finite-list conclusion follows because none of the required parameters were removed.

Pull the resolution back along the disc germ. The closure of the graph of its unique punctured lift is the component dominating the disc in the reduced fibre product. Indeed that product is proper over the disc and is the disc itself away from zero in the base. The dominating component is an irreducible curve. Its normalization is proper of degree one and finite, since the special fibre is a compact proper analytic subset of a curve. It is an isomorphism to a smaller disc. This lifts the germ to $Y$, and a local inverse of $F$ finishes the lift. A generic small line germ in a resolution chart through a point over a singular value meets the exceptional set only at the centre, after shrinking. This proves accessibility. See also \cite[Ch.~8]{long}.
\end{proof}

\lead{The boundary of the parameter domain}
For curves one can also ask whether the functions extend past the boundary of the disc. Take the full continuation of a curve branch in $\C^n$ as in Section~\ref{equations}. Suppose its normalized surface $S$ has universal covering $q:\D\to S$. Then the position functions of this covering have no common meromorphic extension across any boundary point of $\D$.

Indeed, an extension would give a small arc on which the tuple is finite and has nonzero derivative, since the poles and the critical points are isolated. Near an interior point $\zeta$ of the arc the extended tuple parametrizes a smooth embedded branch. The labels of this branch agree with $q$ on the disc side, by local inversion. By continuation the label at $\zeta$ belongs to $S$. Thus $q(r\zeta)$ tends to a point of $S$ as $r\uparrow1$. A final segment lies over an evenly covered neighbourhood and stays in one sheet. The inverse on that sheet gives a limit of $r\zeta$ inside $\D$, a contradiction.

For $d\ge2$ the construction of Theorem~\ref{AT-main} admits a stronger choice. For the same $F$, every nonconstant meromorphic function on $M$ pulls back to a function with no meromorphic extension across any boundary point of $\D^d$ \cite[Ch.~28, Prop.~7, pp.~499--501]{long}. For an embedded analytic set this applies to each nonconstant coordinate in Corollary~\ref{AT-equations}. This conclusion uses the additional construction there.

\subsection{Covering positions while attaining every place}\label{both}
Let $\pi:M\to\C^n$ be the position map of a full connected regular continuation of dimension $d>0$. Put $A=\pi(M)$, with the subspace topology. For $d\ge2$, Theorem~\ref{AT-main} gives a regular covering over a conull open set of places. Different places can have the same position. In any dimension we ask when one tuple can attain every place and cover a dense set of positions.

\lead{Criterion}
A connected component of $A_d$ is dense in $A$ if and only if there is a surjective local biholomorphism $g:\D^d\to M$ with $\Aut(\pi g)=\G$ such that on some connected invariant open set $\pi g$ regularly covers a dense subset of $A$ with full deck group the restriction of $\G$. One can bound the number of orbits per place by $5L_1+1$ for $d=1$ and $4d+3$ otherwise.

Necessity follows from Theorem~\ref{dense}. Here even a topological covering onto a dense subset suffices for necessity. Indeed $\pi g$ is locally an embedding, so an evenly covered neighbourhood in the image is locally an embedded complex manifold.

For sufficiency let $W$ be a dense component of $A_d$. Over $W$ the position map is biholomorphic. Any embedded germ of dimension $d$ contained in the local $d$-manifold at a point of $W$ must equal its germ there. Thus there is exactly one place over that point. Identify $W$ with its open lift in $M$. The lift need not be dense in $M$.

\lead{Two or more parameters}
If $W=M$, use Theorem~\ref{AT-main}. Otherwise, following \cite[Ch.~28, Thm.~9, pp.~502--503]{long}, first carry out the construction of Lemma~\ref{AT-before} over $W$. Choose $y_*$ with a unique representative and a small closed coordinate ball $K$ centred at $y_*$ in the open set of such values. Use a second tree over $M\sm K$, which is connected since paths can be detoured round the ball. The two trees cover all of $M$ between them.

Join the trees by one further edge between unused face patches outside $K$, shrinking $K$ if necessary. Its connecting path and thin neighbourhood can stay outside $K$. They may meet the earlier connecting regions, since we count this edge separately. Apply the finite approximation and exhaustion to the joined tree, keeping the image restrictions for each piece. Each tree costs at most $2d+1$ preimages and the extra edge at most one. This gives $4d+3$, and $y_*$ still has a unique preimage.

Puncture an interior edge of the first tree away from the join. The cores still cover. Apply the selection lemma over $W$ using the first tree alone, with an extra visit on the slice being removed. The graph needs to be proper over $W$ only. The circle about the slice gives connectedness as in Theorem~\ref{AT-main}, and the unique representative of $y_*$ gives the full group. The resulting image is conull in $W$ and hence dense in $A$.

\newpage
\lead{One parameter}
We join two slit discs. The first supplies the covering region. The second must still attain all but one value after the cut. For this we use the multiplicity bound in Lemma~\ref{slit}.

Take a disc $V$ biholomorphically embedded as a conull open part of $W$ \cite{A-inside} and choose $y_*\in V$. Take a surjective local biholomorphism $F:\D\to M\sm\{y_*\}$ of valence at most $L_1$ \cite{A-spread}. Put $q=Fh$ on a second disc, with $h$ from the proof of Lemma~\ref{slit} for $m=3$. Before puncturing, the polynomial of degree five in that proof gives between three and five preimages for each value of $h$.

Choose $z_0$ with $q(z_0)\in V$. Lift a straight segment from $h(z_0)$ towards the unit circle maximally through $h$, starting at $z_0$. The lift is a proper simple ray. An accumulation point in the disc at the end would give a local inverse continuing the lift, or would map to the unit circle. The ray projects injectively onto part of the straight segment, so cutting along it removes at most one preimage of each value of $h$. Thus after cutting along it the second disc still represents every point except $y_*$ at least twice.

The $q$-image of a short initial piece is a simple arc in $V$. Continue this arc to a piecewise smooth simple proper ray in $V$ avoiding $y_*$, and slit $V$ along it. Each slit complement is simply connected. In the one-point compactification of the disc the deleted ray together with infinity is a Jordan arc.

Choose a small open rectangle in a common image chart across an interior portion of the cut, avoiding $y_*$. In one slit disc identify an open half-rectangle with the corresponding half of this rectangle. In the other use the opposite half. Only the open middle interval is added. No endpoint or unused bank is included. This gives a Hausdorff surface since each retained point off the join has a neighbourhood away from its slit, and the rectangle separates points on the join. The two half-rectangles are contractible, so van Kampen gives simple connectivity.

The identity and $q$ now define a local biholomorphism onto $M$ of valence at most $1+5L_1$. Along the middle interval the one added representative replaces two removed ones. Only one point lies over $y_*$. Every other value still has at least two representatives.

\lead{Why the joined surface is a disc}
It is simply connected by the gluing argument. A sequence tending to an unused bank has no limit point in the joined surface, so it is noncompact. If it were the plane, lift the map to the universal cover of $M$. Each fibre of the lift is contained in a fibre of the original map, so the lift has finite valence. A disc lift is constant by Liouville’s theorem. A plane lift is a polynomial by Picard’s theorem, hence affine by local inversion. Its projection would have either infinite valence or one sheet everywhere.

For a sphere target, Picard’s theorem makes the singularity at infinity of a finite-valent meromorphic function on the plane removable as a map to the sphere. The extended map is rational. A rational map of degree $n>1$ has total ramification $2n-2$ by Riemann--Hurwitz, while infinity alone contributes at most $n-1$. A degree-one map on the plane misses one point of the sphere. Thus the joined surface is a disc in all three cases.

\lead{Introducing the group}
Puncture the first slit disc away from $y_*$. The second slit disc still supplies the lost value. Move the puncture to zero in a disc coordinate on the joined surface and precompose with $P$ of \eqref{puncture}. A small loop in the first part generates the fundamental group, so its entire lifted region is connected. Its image is dense in $A$. Any symmetry of $g$ agrees over $y_*$ with a deck transformation of $P$, since the point over $y_*$ before precomposition was unique. Local inversion and the identity theorem give equality everywhere. A symmetry of the position tuple preserves the place, as in Theorem~\ref{places}. The image is conull in $W$, which need not give a conull set of places in $M$. Taking $W=M$ and $\pi=\id$ gives one conull covering region for any connected Riemann surface.

\clearpage
\subsection{Which part of one map gives a covering?}\label{regions}
Fix a surjective local biholomorphism $f:U\to M$ of connected manifolds, invariant under a properly discontinuous group $G$. No nonidentity element can fix a point. Factor $f$ as
\[
                 U\xrightarrow{\ p\ }U/G\xrightarrow{\ q\ }M .
\]
The second map is a local biholomorphism. The connected invariant open sets on which $f$ is a regular covering with one $G$-orbit per fibre and dense image are precisely
\[
       D_0=p^{-1}(s(V)),\qquad q s=\id_V,\qquad
       \pi_1(V)\xrightarrow{s_*}\pi_1(U/G)\longrightarrow G
       \ \text{surjective}.
\]
Here $V\subseteq M$ is connected, dense and open, $s$ is holomorphic, and the last arrow is the monodromy of $p$. Indeed $D_0/G\to V$ must be a biholomorphism, giving the section. Conversely its image is open and the restriction of $p$ has connected source precisely by the displayed monodromy condition. Transitivity and uniqueness of lifts give the full deck group on this region \cite[Ch.~28, Prop.~8]{long}.

\lead{Density in the source}
If $D_0$ is dense in $U$, then $f$ has one orbit on every fibre, by the inverse chart argument after Theorem~\ref{AT-main}. The same conclusion holds if $D_0=f^{-1}(V)$ for a dense open $V$, since $f$ is open. Neither condition follows from density of the image alone.

Now allow critical points. Take a domain $U\subseteq\C^d$ and an invariant holomorphic surjection $f:U\to M$ to a connected $d$-manifold. Assume only that equal values within some dense open subset of $U$ imply equal $G$-orbits. Put $R=\{u:\rank df_u=d\}$ and $M^\circ=f(R)$. By \cite[Ch.~28, Thm.~10 and Cor.~11]{long} the restriction $R\to M^\circ$ is a connected regular covering. The map on the whole domain has one orbit on every fibre if and only if each $y\in M$ has a small coordinate ball $B$ for which the monodromy image of $\pi_1(B\cap M^\circ)$ in $G$ is finite. The test always passes if the torsion elements generate a finite subgroup, or if locally the branch divisor on the quotient part lies in a divisor with simple normal crossings in $M$. For torsion-free $G$ the covering is unramified on the whole target.

\lead{Prescribing periods}
The period of a symmetry of a map on $\D^d$ is the image in $\pi_1(M)$ of a path from a base point to its translate. For $d\ge2$ choose a finite or countable list of periods, a locally finite positive Radon measure $\mu$ and $\epsilon>0$. There is a surjective local biholomorphism whose full group is free with these periods on a basis, up to base path, and with at most $2d+1$ orbits in each fibre. The points with several orbits lie in an open set of measure less than $\epsilon$. Given any closed discrete set $E\subset M$ one may at the same time require a single orbit throughout a neighbourhood of $E$ \cite[Thm.~1.1]{A-attainment}. See \cite[Ch.~8, pp.~62--63]{long}. No place is omitted.

\lead{Deck transformations without transitivity}
The full deck group need not be transitive. For $R(t)=t^3-3t$ in Section~\ref{ends}, delete the critical values from the target plane and their inverse images from the source. The resulting connected three-sheeted covering has monodromy generated by two transpositions. They are distinct by transitivity, so the monodromy is the full symmetric group on three letters. A deck transformation commutes with both transpositions and therefore acts trivially on the fibre. The deck group is trivial although each fibre has three points.

\lead{Allowing disconnected regions}
In Section~\ref{both} allow disconnected covering regions and $G=1$. Then density of $A_d$ suffices. Use the unpunctured map of Lemma~\ref{AT-before}, or in dimension one the joined disc built over all of $M$. A value with just one preimage forces the full symmetry group to be trivial by local inversion, also for the position tuple. Choose disjoint inverse sheets over a dense union of balls in $A_d$ as in Theorem~\ref{dense}. Their union maps biholomorphically onto that union of balls. For a nontrivial group acting freely on the region, the full deck group condition forces the image to be connected by Theorem~\ref{denseclass}.

\clearpage
\subsection{One tuple for a system of equations}\label{unified}
\begin{proof}[Proof of Main Theorem~\ref{main-result}]
For $d\ge2$ apply Theorem~\ref{AT-main} to $Y$ and take any of the regions $D_j$. For $d=1$ use Section~\ref{both} with $W=M=Y$ and the identity as position map. The first slit disc contributes at most one preimage and the second at most $5L_1$. On the seam a single point replaces two deleted points. After puncturing and composing with $P$, each remaining preimage gives one orbit. Thus the bound is $1+5L_1=71$, since $L_1=14$ in \eqref{bound}. In both cases the image germ of $\pi g$ at $t$ is $g(t)$. A symmetry of $\pi g$ therefore preserves $g$, and the converse is immediate.

For the system of equations let $X$ be its reduced irreducible zero set of dimension $d$. Put $R=X_{\reg}$. There is a holomorphic surjection $H:\D^d\to X$ with full symmetry group $\G$ of \eqref{puncture} and a connected invariant open set $D_0\subseteq\D^d$ such that
\[
  H(D_0)=V\subseteq R,\qquad D_0/\G\simeq V,\qquad
  \overline V^{\,X}=X.
\]
Every parameter over $R$ has rank $d$. The set $V$ is open and conull in $R$, and $H|_{D_0}$ is a regular covering with full deck group $\G|_{D_0}$. Every equation holds on the entire polydisc. For a polynomial system the same substitution therefore gives the injection of coordinate rings in Section~\ref{equations}.

For $d\ge2$ apply Corollary~\ref{AT-equations} and keep one of its covering regions. For $d=1$ take the normalization $\nu:S\to X$ as in Section~\ref{equations}. Use Section~\ref{both} with $W=S$ and the identity position map to obtain $g:\D\to S$ and a connected covering region over a conull open part $V_1\subseteq S$. Set $H=\nu g$. Each point of $R$ has a unique lift under $\nu$, so the orbit bound is unchanged.

The set $E=\nu^{-1}(X\sm R)$ is closed discrete. Delete $g^{-1}(E)$ from the covering region only. It is closed discrete in the disc by local inversion. The remaining region $D_0$ is connected, since a compact path meeting a closed discrete set can be detoured around the finitely many points it meets. Over $V=\nu(V_1\sm E)$ the covering property and transitivity persist. Any deck transformation on $D_0$ agrees with a group element at one point, hence everywhere by uniqueness of lifts. As $\nu$ is biholomorphic over $R$, $V$ is conull there.

On the entire disc any symmetry of $H$ preserves $g$ over $R$, since a smooth value has just one lift through $\nu$. Continuity gives the same equality on the remaining discrete set. Conversely each symmetry of $g$ preserves $H$. This proves the full group assertion. The preimages of the singular points remain in the domain of $H$.
\end{proof}

Thus one tuple attains every solution, including the singular ones. On $D_0$ two parameters give the same point precisely when they belong to the same orbit. This gives the global representation of simultaneous polynomial equations asked about in \cite[p.~8]{A-yang}, with automorphy understood as invariance.

\lead{Projective equations}
The construction works in the same way for an irreducible projective variety $X$. Choose a homogeneous coordinate $x_0$ not vanishing identically on $X$. The pullbacks of the $x_j/x_0$ are single-valued invariant meromorphic functions. On the chart $x_0\ne0$ they satisfy all the dehomogenized equations, hence these identities hold meromorphically on the polydisc. At a point above $x_0=0$ use any nonvanishing homogeneous coordinate as denominator. These charts recover the holomorphic map to $X$, including the points at infinity.

\lead{Reducible systems}
One applies the statement to each positive-dimensional irreducible component. A point component takes a constant parameter. This distinction already occurs for $xy=0$. On a connected domain the product of two holomorphic functions can vanish identically only if one factor does. No single such tuple can meet the regular points of both axes. This is the obstruction in Theorem~\ref{systems}.

\clearpage
\section{Which domains and groups are admissible?}\label{pairs}
Theorem~\ref{denseclass} includes a covering region in the data. Now fix a domain $U$ and a group $G$. Which sets of regular points can invariant maps on $U$ attain exactly? A fibre may contain several orbits. For $z\mapsto z^2$ on $\C$ with the trivial group, the two points over $1$ are in different orbits.

Let $X\subset\Omega\subset\C^r$ be a reduced analytic set, closed in the open set $\Omega$, with $d=\dim X>0$. Put $R=X_{\reg}$. Let $U\subset\C^d$ be a domain and $G\le\Aut(U)$. For $A\subseteq R$ call $(U,G)$ \emph{admissible for $A$} if there is a holomorphic map $f:U\to X$ with
\[
             f\gamma=f\quad(\gamma\in G),\qquad f(U)\cap R=A.
\]
We give a test in coordinates, then describe the pairs up to conjugacy for full regular coverage. In dimension zero $U$ is one point, its effective group is trivial and the possible traces are singletons of $X$. See \cite{A-pairs} and \cite[Chs.~15, 21 and 27]{long} for other forms of the tests.

\lead{Local data}
Cover $U$ by interiors of closed polydiscs $K_i$ of centres $a_i$ and radii $r_i$, using rational coordinates and radii, with the concentric closed polydiscs of radii $2r_i$ still in $U$. Take a compact exhaustion $(L_j)$ of $X$ whose relative interiors cover $X$, with $L_j\subset L_{j+1}$. On each $K_i$ choose an integer $m_i\ge1$ and vectors $c_{i,\alpha}\in\C^r$, for $\alpha\in\mathbb Z_{\ge0}^d$, with $\|c_{i,\alpha}\|_\infty\le m_i$. Form the sums
\[
       F_i(z)=\sum_\alpha c_{i,\alpha}
              \left(\frac{z-a_i}{2r_i}\right)^\alpha,\qquad B_i=F_i(K_i).
\]
We test membership in the target, invariance and the exact regular image.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $i$, some $L_j$ contains the values of $F_i$ on a countable dense subset of $K_i$.
\item Require $F_i(u)=F_j(v)$ on a countable dense subset of
\[
       \{(u,v)\in K_i\times K_j:v=\gamma u\text{ for some }\gamma\in G\}
\]
for each $i,j$. The identity in $G$ imposes agreement on overlaps.
\item Write $A$ as a countable union of compact sets, rejecting $A$ if impossible. Require every piece to be contained in $\bigcup_i B_i$ and every $B_i$ to be contained in $A\cup(X\sm R)$.
\end{enumerate}
The last test compares compact sets with countable unions of compact sets, since $X\sm R$ is closed in $X$. To test $K\subseteq\bigcup_j C_j$ form the tree of finite strings of closed balls with rational centres and positive rational radii less than $2^{-j}$ at step $j$. Each ball must meet $K$, miss $C_j$ and lie in the interior of its predecessor when there is one. Require that there be no infinite branch. Indeed, a branch gives a point in $K$ missed by all the $C_j$, by nested compactness. Conversely, about any missed point we can choose such balls successively with the point in their interiors. Empty or finite lists may be padded by empty sets.

\lead{Other target spaces}
The tests also work for a reduced complex space $X$, including a projective variety. Fix a countable cover by open sets presented as analytic subsets of coordinate domains. Allow the choice of a covering family of the $K_i$ and one such target chart for each $i$. Use its coordinates for $F_i$ and its own compact exhaustion in (i). In (ii) and (iii) compare points and sets in $X$ itself, using a compatible metric and a countable dense set of centres for the balls. Any given map admits such choices by shrinking each source polydisc until its closed double maps into one chart. Conversely, equality in $X$ glues the local maps. For source domains in $\PP^d$ take the $K_i$ in affine charts and use the projective coordinate test in place of the affine one in Theorem~\ref{pairclasses}. The proofs below give Theorems~\ref{pairtest} and~\ref{pairclasses} for these targets.

\lead{Regular parameters}
In each $\operatorname{int}K_i$ take the open set where some $d\times d$ minor of the derivative in target coordinates is nonzero. Exhaust it by compact sets. The union of their images, intersected with the smooth $d$-dimensional locus, gives exactly the values having such a parameter, by the inverse function theorem.

\newpage
\begin{thm}[Admissibility and exceptional points]\label{pairtest}
The pair is admissible for $A$ exactly when one choice passes (i)--(iii). Its tuple has image $\bigcup_i B_i$. For $y\in R$ the following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The point $y$ is a limit of values of the tuple and is never attained.
\item $y\in\overline A\sm A$.
\item $\inf_i\operatorname{dist}(y,B_i)=0$ and $\operatorname{dist}(y,B_i)>0$ for every $i$.
\end{enumerate}
For $A=R$ there are no such points.
\end{thm}
\begin{proof}
For an invariant tuple, Taylor expansion and the Cauchy estimates on the larger polydiscs give the required bounds. Each compact image lies in some $L_j$. The trace on $R$ is a countable union of compact sets since $R$ is relatively open in $X$ and each $B_i$ is compact. Both inclusions in (iii) follow.

Conversely, the coefficient bound gives absolute uniform convergence on $K_i$ and holomorphy on its interior. Closedness of $L_j$ and continuity extend (i) and (ii) to the entire sets tested. The sums therefore glue to a holomorphic invariant tuple. The two inclusions give exactly its regular image. Compactness of $B_i$ proves the distance criterion. Near $y\in R$ the image agrees with $A$, which proves (b).
\end{proof}

Values on a countable dense subset of $K_i$ determine distances to $B_i$. The tests need not terminate. To prescribe the whole image $E$, test $E=\bigcup_i B_i$ in (iii).

\lead{Limits along a path}
If $f(u_k)$ tends to an omitted value, then $u_k$ leaves each compact subset of $U$, since every such subset has compact image. A continuous path approaching an omitted $y$ exists precisely when the open sets $f^{-1}(B(y,1/j))$ have nonempty connected components $V_j$ with $V_{j+1}\subseteq V_j$. Connected tails of a path give the components. Conversely join a point of $V_j$ to a point of $V_{j+1}$ inside $V_j$ and concatenate these paths. To require a particular parameter limit $\xi\in\partial U$, first intersect each inverse image with $B(\xi,1/j)$. For escape to infinity in $\C^d$ intersect instead with $\{\|u\|>j\}$. In a product of spheres use one decreasing neighbourhood basis of the joint target value in finite or reciprocal charts.

\begin{thm}[Pairs up to conjugacy]\label{pairclasses}
For $A=R$, use the normal space, branch divisor and ordinary subgroup $(Q,B,N)$ of part~\textup{(1)} of Theorem~\ref{denseclass}, with $Q$ in place of $X$. Require the affine coordinate test of part~\textup{(2)} and retain the data precisely when the resulting pair passes Theorem~\ref{pairtest}. Discard the choice of coordinates. Two retained data give the same class if and only if an isomorphism of their normal spaces carries the divisors and ordinary subgroups to one another. The same holds for any $A$ containing a nonempty open subset of the smooth $d$-dimensional locus.
\end{thm}
\begin{proof}
Coverage of such an open set forces rank $d$ somewhere by Sard’s theorem. The graph of each $\gamma\in G$ is a closed irreducible analytic subset of
\[
              \{(u,v)\in U^2:f(u)=f(v)\}.
\]
Choose $u$ over a smooth value with $f$ of full rank at $u$, hence also at $\gamma u$. By local inversion the relation agrees with the graph near this pair. Thus the graph is an irreducible component. Local finiteness of components implies that only finitely many graphs meet a given product of compact sets. Thus the action is properly discontinuous.

Now take $Q=U/G$. The completion and coordinate arguments of Theorem~\ref{denseclass} apply before any covering region is selected. They reconstruct $U$ and its action up to a change of coordinates. A conjugacy descends to an isomorphism preserving $B,N$. Conversely such an isomorphism lifts on the ordinary covers and extends by uniqueness of the normal completion. Admissibility is invariant under conjugacy, so the test is independent of the chosen embedding. For any trace the classification still applies to properly discontinuous actions. Without this assumption a constant tuple already permits every group.
\end{proof}

\clearpage
\subsection{Which exceptions are forced by the parameter pair?}\label{alltargets}
Section~\ref{prescribed} allows the parameters to vary. Now fix $U,G$ and the regular image $A$ as in Theorem~\ref{pairtest}. For a point $y$ of $X$, possibly singular, put $d_i=\operatorname{dist}(y,B_i)$. A choice passing (i)--(iii) hits $y$ precisely when one $d_i$ vanishes. It approaches and omits $y$ precisely when all $d_i>0$ but $\inf_i d_i=0$. Thus $y$ is a forced exception exactly when at least one choice passes and every passing choice approaches $y$ without attaining it. A single passing choice with some $d_i=0$ or with $\inf_i d_i>0$ rules this out. Requiring existence excludes the empty class of maps.

\lead{Limits and paths}
A sequential limit need not be accessible along a path. To the annulus $1/2<|z|<1$ adjoin the sectors $2^{-j}<|z|<3/4$, $\arg z\in I_j$, where $j\ge2$ and the $I_j$ are disjoint nonempty open intervals in $(0,1)$. For the inclusion into the disc, zero is a limit. A path tending there would eventually stay in a single sector, which is impossible \cite[\S1.3]{A-pairs}.

For sectorial lifting with a prescribed analytic set of omissions see \cite[Thm.~1]{sector26}. With a freely chosen map one can require a limit on the outer face of the polydisc. Let $M$ be a connected $d$-dimensional component of the smooth locus of a reduced analytic space. For any analytic arc in $M$ off its centre with centre in $\overline M\sm M$, and any ray, one can lift on a sector about that ray with a limit in $\partial\D\times\D^{d-1}$, nontangentially in the first coordinate. One surjective local biholomorphism $\D^d\to M$ works for all these arcs, with full group a product of $d$ copies of a fixed torsion-free Fuchsian group of the first kind and at most $2d+1$ orbits per point \cite{A-valence} \cite[Ch.~10, Thms.~1.2--1.3]{long}. In Corollary~\ref{AT-equations} the limit is instead an interior point removed from the parameter domain.

\lead{One pair for all targets}
For fixed $(U,G)$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is an invariant holomorphic surjection $U\to\D^d$.
\item Every connected complex $d$-manifold admits an invariant holomorphic surjection onto it from $U$.
\end{enumerate}
Indeed compose in (i) with a surjection from Theorem~\ref{manifold}. Conversely take the target to be the polydisc. Resolution gives the same test for all reduced irreducible analytic spaces of dimension $d$.

The equivalence for manifolds still holds if both maps are required to have full symmetry group $G$. One can even require infinitely many $G$-orbits of full-rank preimages over every point in (ii). It suffices in (i) to omit a set of packing dimension less than $2d$. These stronger statements use the transfer theorem in \cite[Ch.~16, \S5]{long}. Mere composition need not preserve the full group.

\lead{Changing the source on a small set}
For the opposite direction of comparison, a single relatively closed polar set $E\subset\D$ of Hausdorff dimension zero can be chosen so that $(\D\sm E)^d$ is connected and no holomorphic map from it onto $\D^d$ exists, simultaneously for all $d\ge1$ \cite[Ch.~11, Thm.~15.1]{long}. Even the trivial group then fails (i). The smallness assumption in the preceding transfer result concerns missing \emph{target} values.

\lead{Requiring exactly the given group}
For the sums in Theorem~\ref{pairtest} one can impose $\Aut(f)=G$ as well. In addition to invariance, for each $\gamma\in\Aut(U)\sm G$ require some $i,j$ and $u\in\operatorname{int}K_i$ with $\gamma u\in\operatorname{int}K_j$ and $F_i(u)\ne F_j(\gamma u)$. The inequality is open, so a countable dense set of candidate points suffices for each $\gamma$. This does not make the set of possible $\gamma$ countable. If a single orbit is required over each $y\in A$, impose also that any $u\in K_i,v\in K_j$ with $F_i(u)=F_j(v)\in A$ satisfy $v\in Gu$. These two extra requirements are distinct.

\clearpage
\subsection{Prescribing the number of orbits}\label{counts}
Let $A$ be a connected open subset of a $d$-dimensional component of the regular locus. Fix integers $1\le m\le k$. We now require a surjective local biholomorphism $f:U\to A$ invariant under $G$ with
\[
                        m\le\#(f^{-1}(a)/G)\le k\qquad(a\in A).
\]
Passing to the quotient turns the orbit count into the number of points in a fibre. We use this observation to give the classification from \cite{A-orbit} and \cite[Ch.~11, Thms.~4.1--4.2 and Prop.~4.3]{long}.

\lead{The intermediate manifold}
Take a countable family of labelled coordinate balls in $A$, allowing repetitions. Over each connected component of a pairwise overlap either identify the two copies by the identity on the base or leave them separate. Require the identifications to be reflexive, symmetric and transitive at each point. Require the graph of balls joined by identifications to be connected. At each $a\in A$ require between $m$ and $k$ classes among the labels containing $a$.

The glued space $Y$ is a connected manifold. The images of open subsets of balls are open since every identification is on an open set. Distinct points over the same base point have disjoint neighbourhoods by the component rule and transitivity. Thus $Y$ is Hausdorff. The resulting local biholomorphism $q:Y\to A$ has the required numbers of points per fibre.

Choose a normal subgroup $H\lhd\pi_1(Y)$ and let $p:Y_H\to Y$ be its connected covering. Take each open embedding $Y_H\to\C^d$, using the coordinate test of Theorem~\ref{denseclass} with empty divisor. In these coordinates use $f=qp$ and $G=\Deck(p)$. For a given pair retain only equivariantly biholomorphic actions. To require the full group apply the last test of Section~\ref{alltargets}.

Conversely every solution gives a free properly discontinuous action by local inversion and the graph argument. Take $Y=U/G$ and a countable atlas of inverse charts for $q$. Two inverse sections agree on a relatively open and closed part of their overlap, giving exactly the rule above. The covering $U\to Y$ recovers $H$. Thus two choices give the same presentation up to equivariant biholomorphism over $A$ precisely when an isomorphism of their intermediate manifolds over $A$ identifies the subgroups.

\lead{One extra orbit}
For $k=m$ the map $q$ is a covering. Disjoint inverse sections over a small common ball exhaust each nearby fibre. For $k=m+1$, before imposing the coordinate test, the possible spaces are precisely
\[
 Y=E\sm D,\qquad E\longrightarrow A\ \text{an $(m+1)$-sheeted covering},
\]
where $D$ is closed, meets each fibre at most once and has connected complement. To see this, choose $m$ disjoint inverse sections over each small ball. Give the possible remaining point the last label. On overlaps match equal points and match the unused labels. These permutations are locally constant. At a full fibre all matches persist, and at a smaller fibre $m$ matches persist and determine the last. They satisfy the cocycle law and give the covering $E$. The label map embeds $Y$ openly in $E$. The converse follows by counting.

\lead{The smooth cubic again}
On a simply connected $A$ such an $E$ is trivial. Connectedness puts $Y$ in a single sheet. Surjectivity fills that sheet, forcing $m=1$ with one orbit everywhere. The cubic $Y_d$ of Section~\ref{whole} is simply connected. Every loop moves off $a=0$ by general position. The chart $a\ne0$ is $\C^*\times\C^{d-1}$, and its generator bounds the disc with $b=v=u_3=\cdots=u_d=0$ in $Y_d$. Thus even two orbits cannot suffice with a regular representative over every value. Indeed remove the critical locus upstairs. The remaining domain is connected and still maps onto $Y_d$. Its quotient now has just one sheet, so the domain covers $Y_d$, contrary to Section~\ref{whole}. The branched quotient in that section has a fibre with no regular representative.

\clearpage
\section{Scope of the formal proofs}\label{formal}
\begingroup\fontsize{10}{11.6}\selectfont
In the first two paragraphs, file paths are relative to \lean{ExactImages/Lean}. The archive includes \cite{long} and verification instructions.

\lead{Regular places and manifolds}
The declaration \lean{uniform_coordinates} proves Theorem~\ref{places}. It is in \lean{Uniform/UniformCoordinates.lean}. The bound precedes the ambient dimension and the initial germ. The definitions include the local image germs, both full groups and the orbit counts. The files in \lean{Systems/Continuation} prove Lemma~\ref{A-l:space}. The identity theorem for a fixed equation assumes analyticity near the whole position image. In \lean{Supply.lean}, \lean{uniform} gives a finite bound depending only on $m,d$ for Theorem~\ref{manifold}. For strictness use $m+1$. The slit proof, its numerical bound and the argument with powers of a symmetry are written proofs.

\lead{Systems and curves}
In Theorem~\ref{systems}, \lean{which_relations} and \lean{ComponentImages.one_domain} give the equivalences. The declaration \lean{controlled_dimension} gives the full group and the rank over smooth values with upper bound $m+2d$. The resolution and coordinate ring arguments are written. For a plane equation the \lean{Curves} project constructs the normalization and uses Junnila’s uniformization theorem \cite{A-jj}. See \lean{continued_function_unramified} and \lean{projective_coordinates} for graphs and products of spheres. In \lean{Curves/BranchProfilesCounts.lean}, \lean{prescribed_orbits_iff} treats branch counts on the zero set of one holomorphic function, not identically zero, on a connected open subset of $\C^2$. The covering is taken over an open part of its normalization. Propositions~\ref{marked} and~\ref{allbranches}, the general position and fixed action tests for curves and the puncture criterion are written proofs. For Section~\ref{prescribed} see \lean{exact_system}, \lean{prescribe_system} and \lean{forced_system} in \lean{Systems/Systems/Equations.lean}, and \lean{residual_system} and \lean{surface_system} in \lean{Residual.lean}. The closed-set alternative in \lean{prescribe_system} assumes ambient closedness. The argument for relative closedness and the singular line example are written.

\lead{All covering triples of a Riemann surface}
The files in \lean{Classification/Triples} prove Theorem~\ref{paths} in both directions. The path space and projection are constructed in \lean{Universal.lean}. The statements \lean{path_description} and \lean{full_group} recover the domain, projection and deck group. In \lean{Encyclopedia.lean}, \lean{surfaceTriples} classifies the actual triples, \lean{surfaceClasses} their isomorphism classes and \lean{surfaceGroup} the deck group. The subgroup test here is existence of a function $h$ satisfying (i) and (ii).

For Theorem~\ref{A-t:triples}, \lean{Loops.lean} and \lean{Ribbons.lean} treat the lifted edges, the finite test, witnesses of failure and passage to the limit. The passage from the graph test to conformal planarity uses Koebe’s theorem in the text. Given the standard covering $p_0$, the formal proofs for Theorem~\ref{A-t:coordinates} include the sphere, the normalized differential equation in the other two cases, both tests on $W$, the realizations and the Möbius criterion. The separate \lean{Curves} project proves existence of a standard cover in \lean{SurfaceAtlas.uniformization}. The identification of these models with the inputs to the coordinate formulas is not formalized. Proposition~\ref{ramified} on ramified planar coverings is a written proof.

\lead{Quotients}
The formal proof of Theorem~\ref{axis}, \lean{Axis.separation}, allows arbitrary singular fibres. See \lean{Systems/Axis/Separation.lean} under \lean{ExactImages/Lean}. The smooth cubic and Sections~\ref{obstruction}--\ref{divisor}, including the filling and branching results used there, are treated in writing. The existence proof on p.~\pageref{ram-exists} is also written.

\lead{Higher dimensions}
Theorems~\ref{dense}, \ref{denseclass} and~\ref{AT-main}, Proposition~\ref{AT-badposition}, Corollary~\ref{AT-equations} and the arguments on the curve restriction, compactification, invariant functions and natural boundaries are written proofs. For the fixed cyclic action, \lean{Supplement/DenseBranch.lean} under \lean{ExactImages/Lean} proves that every dense open part of the source still contains representatives of distinct orbits with the same image. The files in \lean{Classification/Proofs} and \lean{Continuation/Checks} verify supporting lemmas. Sections~\ref{both}--\ref{unified}, including the argument with the two slit discs and its application to equations, are written proofs.

\lead{Admissible pairs}
The formal test for a fixed pair is in \lean{ExactImages/Lean/Systems/Atlas}. See \lean{admissible_iff_pass} and \lean{locus_iff_pass}. See \lean{query_forced_limit} in \lean{Queries.lean} for forced limits and \lean{Points.lean} for escaping sequences. In \lean{AllTargets.lean}, \lean{all_targets} gives the manifold equivalences in Section~\ref{alltargets}, including the full group condition. These proofs use a different encoding from Theorem~\ref{pairtest}. The Taylor test, its chart extension, the rank, path and sector arguments, the example with a polar set, Theorem~\ref{pairclasses} and Section~\ref{counts} are written proofs.

\lead{Use of AI tools}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6.3 Astra. The author is responsible for the content.

\clearpage
\endgroup\phantomsection
\pdfbookmark[1]{Appendix. Individual verification links}{prove-links}
\section*{Appendix. Individual verification links}
The following entries on Prove2Me concern the classification of regular holomorphic covering triples by paths (Theorem~\ref{paths}).
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=1.8em,topsep=7pt,itemsep=3pt]
\item \href{https://prove2.me/theorems/59da30b3-c0d4-58bb-ab55-6b14e0b925f8}{Universal covering by based path classes}
\item \href{https://prove2.me/theorems/87a3a02e-04c3-5abb-a828-c40321dcbd5b}{Holomorphic projections and inverse germs}
\item \href{https://prove2.me/theorems/15643cfe-9830-5902-ae58-4b3781a27199}{Path criterion for regular holomorphic coverings}
\item \href{https://prove2.me/theorems/b1bbbac2-2eb7-51f7-8042-4aa26b10745e}{Loop and deck descriptions of the fibres}
\item \href{https://prove2.me/theorems/b722b687-455e-564a-bdb9-f9682fd24409}{Parameter maps and embedded covering triples}
\item \href{https://prove2.me/theorems/a6cf4949-0dd9-5c8a-bc41-0e7e56c1f5b7}{Classification over the base by normal subgroups}
\item \href{https://prove2.me/theorems/f2cc51d7-c022-51b3-8d90-c5c4e1c42c92}{Isomorphisms of regular holomorphic covering triples}
\item \href{https://prove2.me/theorems/97f916a7-29b8-58bb-acf5-86f70964ef92}{Deck group as a quotient of the loop group}
\item \href{https://prove2.me/theorems/c3e7cb12-9f70-505c-a87e-eb2111186ea9}{Descent of the full deck action}
\end{enumerate}
\noindent\href{https://prove2.me/theorems/32310b3a-6bca-5bee-b53e-74980cd2321d}{Shared formal definitions}
\vfill
\noindent{\small\color{navy}Adam Henriksson\quad
\href{https://orcid.org/0009-0008-9510-3630}{ORCID\enspace 0009-0008-9510-3630}\par}
\end{document}